\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,upref}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{linknavy}{RGB}{30,58,95}
\usepackage[colorlinks=true,linkcolor=linknavy,urlcolor=linknavy,citecolor=linknavy]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={A converse to the discrete four-vertex theorem},
            pdfauthor={Kristoffer Josefsson}}

\setlist{topsep=3pt,itemsep=1pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zn}{\mathbb{Z}/n}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Gap}{\mathcal{G}}
\newcommand{\Turn}{\mathcal{T}}
\newcommand{\Ctrl}{\Phi}

\title{A converse to the discrete four-vertex theorem}
\author{Kristoffer Josefsson}
\date{31 December 2026\\ {\small version 2}}

\begin{document}
\maketitle

\begin{abstract}
The discrete four-vertex theorem concerns the circles through consecutive
vertex triples of a convex polygon. If their centers lie inside the
corresponding vertex angles, then the cyclic sequence of their radii is
constant or has at least two local maxima and two local minima. We prove the
converse, conjectured by Tabachnikov: for every $n\ge4$, every cyclic sequence
of $n$ positive numbers with at least two local maxima and two local minima,
counted as plateaus, is the radius sequence of such a polygon. Near every such
sequence the polygon can be chosen to depend in a $C^1$ way on the sequence,
but in general there is no global continuous choice: we give a path of
hexagon data along which none exists. We also prove the companion
converse for the circles tangent to three consecutive sides, or to their
extensions.
\end{abstract}

\section{Introduction}\label{sec:intro}

The four-vertex theorem says that the curvature of a simple closed plane curve
that is not a circle has two local maxima separated by two local minima,
with the values at both minima strictly smaller than those at both maxima.
Gluck~\cite[pp.~295--296]{Gluck1971} proved the converse for continuous
strictly positive curvature. Dahlberg~\cite[Theorem~1.1]{Dahlberg2005}
proved it for smooth signed curvature, provided the two selected maxima
are positive; see \cite{DGPV2007} for the history.

The four-vertex theorem has many discrete versions
\cite{Musin2004,OvsienkoTabachnikov2001,Sedykh1997,Tabachnikov2000,Dahlberg2008,Pak2010}.
In the one studied here the curvature at a vertex of a polygon is the
reciprocal radius of the circle through that vertex and its two neighbours.
Let $P$ be a convex $n$-gon, $n\ge 4$, with vertices $x_1,\dots,x_n$ in cyclic
order. Following Tabachnikov, call $P$ \emph{coherent} if for every $i$ the
center of the circle through $x_{i-1},x_i,x_{i+1}$ lies inside the angle of
$P$ at $x_i$. If $P$ is coherent and no four consecutive vertices lie on a
circle, then the cyclic sequence $r_1,\dots,r_n$ of the radii of these circles
has at least two local maxima and two local minima. This is due to
Musin (see \cite{Tabachnikov2000,Musin2004}); Dahlberg~\cite{Dahlberg2008}
proved a version for simple, locally regular polygons, not necessarily convex,
extending Bilinski's result for convex polygons with obtuse angles~\cite{Bilinski1963}.

In~\cite[Problem~2]{Tabachnikov2008} Tabachnikov conjectured the converse: a
cyclic sequence $r_1,\dots,r_n$ with at least two local maxima and two local
minima should be the radius sequence of a coherent convex polygon. Pak remarks
that he is not aware of a nontrivial discrete version of the converse
four-vertex theorem \cite[\S21.10, p.~206]{Pak2010}. We prove Tabachnikov's
conjecture.

Local extrema are counted as by Dahlberg \cite{Dahlberg2008}. A
\emph{plateau maximum} of a cyclic sequence is a maximal run of equal
consecutive terms, not the whole sequence, whose two outside neighbours are
both strictly smaller. Plateau minima are defined in the same way. Two
extrema are \emph{distinct} if their runs are disjoint. A polygon is
\emph{strictly convex} if, for each edge, all other vertices lie in the same
open half-plane bounded by the line of that edge.

\begin{theorem}\label{thm:main}
Let $n\ge 4$ and let $r_1,\dots,r_n>0$ be a cyclic sequence with at least two
distinct plateau maxima and two distinct plateau minima. Then there is a
simple, strictly convex, coherent polygon $x_1,\dots,x_n$, listed
counterclockwise, whose circle through $x_{i-1},x_i,x_{i+1}$ has radius $r_i$
for every $i$.
\end{theorem}

Two distinct plateau maxima already force two distinct plateau minima, and
conversely (Lemma~\ref{lem:dfv-plateau}), so either half of the hypothesis
suffices. Figure~\ref{fig:example} shows an example.

\begin{figure}[t]
\centering
\includegraphics[width=0.6\textwidth]{tabachnikov/figures/example.pdf}
\caption{A coherent convex octagon with curvatures
$(3,1.2,2.2,0.8,2.6,1,1.6,0.7)$, and its eight circles through consecutive
vertex triples. Their centers lie inside the vertex angles.}
\label{fig:example}
\end{figure}

The hypothesis is also necessary, so the theorem is sharp.

\begin{corollary}\label{cor:iff}
Let $n\ge4$, and let $r_1,\dots,r_n$ be positive numbers that are not all
equal. Then $r$ is the radius sequence of a coherent convex polygon if and
only if $r$ has two distinct plateau maxima and two distinct plateau minima.
\end{corollary}

\begin{proof}
One direction is Theorem~\ref{thm:main}. Conversely, a coherent convex
polygon is simple, and its circumcenters lie in the closed vertex sectors,
which is Dahlberg's local regularity \cite{Dahlberg2008}. It is not inscribed
in a circle, since otherwise $r$ would be constant. Dahlberg's discrete
four-vertex theorem \cite{Dahlberg2008}, whose extrema are plateau extrema
with distinct runs, gives the two maxima and two minima.
\end{proof}

\begin{remark}[The wording of the problem]\label{rem:wording}
Tabachnikov's hypothesis with strict extrema, $r_{i-1}<r_i>r_{i+1}$, is a
special case of ours. With weak extrema, $r_{i-1}\le r_i\ge r_{i+1}$, the
statement is false: $r=(2,1,1,1)$ has the weak maxima $r_1,r_3$ and minima
$r_2,r_4$ but only one plateau maximum, so by Corollary~\ref{cor:iff} it is not
a radius sequence. Constant sequences are realized by regular $n$-gons.

Four consecutive vertices $x_{i-1},x_i,x_{i+1},x_{i+2}$ of a coherent convex
polygon lie on a circle exactly when $r_i=r_{i+1}$. If they do, the circles at
$x_i$ and $x_{i+1}$ coincide. Conversely, if $r_i=r_{i+1}$, these two circles
share the chord $x_ix_{i+1}$, the radius and the side of their centers, so they
coincide.
\end{remark}

\begin{remark}[Turning angles]\label{ex:turning-angle}
The choice of discrete curvature matters. If the curvature at a vertex is the
exterior angle, even the forward theorem fails: the convex quadrilateral
$(0,0),(3,0),(4,1),(0,2)$ has exterior angles
$\frac\pi2,\ \frac\pi4,\ \frac\pi2+\arctan\frac35,\ \frac\pi2+\arctan\frac14$,
with one local maximum and one local minimum. For generic equilateral convex
polygons an angle version does hold \cite[Corollary~21.6]{Pak2010}.
\end{remark}

It is convenient to work with the curvatures $\kappa_i=1/r_i$.

\begin{definition}\label{def:dfv}
A cyclic sequence $\kappa\in\R^n$ has a \emph{strict four-vertex window} at
level $c\in\R$ if there are integers $i_1<i_2<i_3<i_4<i_1+n$ with
\begin{equation}\label{eq:dfv}
  \kappa_{i_2},\ \kappa_{i_4} \;<\; c \;<\; \kappa_{i_1},\ \kappa_{i_3},
\end{equation}
indices read mod $n$.
\end{definition}

By Lemma~\ref{lem:dfv-plateau}, the hypothesis of Theorem~\ref{thm:main} says
exactly that $\kappa=1/r$ has a strict four-vertex window.

\paragraph{Further results.}
Near every sequence with a strict four-vertex window the polygon can be chosen
to depend in a $C^1$ way on the data (Theorem~\ref{thm:local}). A global
continuous choice does not exist, even along a path of hexagon data
(Theorem~\ref{thm:hexagon}); the obstruction is the radius of the smallest
enclosing circle. Tabachnikov also conjectured
\cite[Problem~2]{Tabachnikov2008} a converse for the circles tangent to three
consecutive sides, whose radii satisfy the discrete four-vertex theorem of
Wegner~\cite{Wegner1994,Tabachnikov2000}. Section~\ref{sec:side-tangent} proves
it, by a separate construction, for circles tangent to the sides or their
extensions.

\paragraph{Formal verification.}
All theorems and corollaries stated in this paper are verified in Lean~4 with
Mathlib~\cite{GluckLean}; Theorem~\ref{thm:hexagon} is verified for
counterclockwise hexagons, to which it reduces by a reflection, since the
orientation is constant along a continuous path. The formal proofs use only the standard foundational
axioms (propositional extensionality, classical choice, and quotient
soundness), with no unproved placeholders and no trusted external evaluation.
The remarks and Example~\ref{ex:mixed-sign} are proved in the text only.

\section{The method}\label{sec:method}

We build the polygon from its edge lengths. Write $2h_i$ for the length of the
edge from vertex $i$ to vertex $i+1$. A chord of length $2h$ in a circle of
curvature $\kappa$ makes the angle $\arcsin(\kappa h)$ with the tangent at
either end. So if the circle through three consecutive vertices is to have
curvature $\kappa_i$, the polygon must turn at vertex $i$ by
\[
  \theta_i=\arcsin(\kappa_ih_{i-1})+\arcsin(\kappa_ih_i).
\]
Laying the edges end to end with these turns, the polygon closes up after one
revolution exactly when three real equations hold: the two coordinates of the
closure gap vanish, and the total turn is $2\pi$. It therefore suffices to
solve three equations in the $n$ positive half-lengths $h_i$, subject to the
bounds $\kappa_i h_{i-1}<1$ and $\kappa_i h_i<1$. Every such solution gives a
simple, strictly convex, coherent polygon (Section~\ref{sec:setup}).

\begin{figure}[t]
\centering
\includegraphics[width=0.84\textwidth]{tabachnikov/figures/method.pdf}
\caption{The method for the curvatures
$(1,\allowbreak\,0.94,\allowbreak\,0.63,\allowbreak\,0.44,\allowbreak\,1.75,\allowbreak\,1.88,\allowbreak\,1.25,\allowbreak\,0.56,\allowbreak\,0.5)$.
(a) Four active edges $e_0,\dots,e_3$ (shaded) and the eight curvatures at
their ends (black). (b) A regular anchor: the other edges have length zero, and
the vertices between two active edges are a single point (open circles). The two
arcs on an active edge have the curvatures at its two ends, and the turn at a
corner is the sum of the chord angles of the two arcs meeting there. (c) The
other edges are opened to small positive lengths, keeping every prescribed
curvature. (d) Another polygon with the same curvatures.}
\label{fig:method}
\end{figure}

The main idea is to put all the length on four edges
(Figure~\ref{fig:method}). If every other edge has length zero, the vertices
between two consecutive long edges collapse to one point. The turn there
involves only the first and the last of the collapsed curvatures, so the three
equations have four unknowns and involve only the eight curvatures at the ends
of the four chosen edges. A positive solution at which the three equations have
rank three is a \emph{regular anchor}. The implicit function theorem then opens
every edge of length zero to a small positive length while keeping all the
prescribed curvatures (Section~\ref{sec:anchor}). With the curvatures as
parameters, the same argument gives the local $C^1$ dependence.

It remains to choose the four edges so that a regular anchor exists. We remove
repeated consecutive curvatures and rescale so that the curvature at vertex $0$
is $1$. The four edges are the two edges at vertex $0$ and the two edges at a
second vertex $i$, chosen as in Table~\ref{tab:cases}. There $H$ is the position
of the maximum; in cases (F) and (N) vertex $0$ is the highest local maximum
other than $H$. The \emph{forward flag} is a number computed from the curvatures
next to $0$ and $H$, and the \emph{backward flag} is its mirror image
(Section~\ref{ss:split}). The equations depend on five numbers only
(Section~\ref{sec:system}), and the intermediate value theorem, in one or two
dimensions, solves them (Section~\ref{sec:constructions}). Most of the solutions
are quadrilaterals with perpendicular diagonals.

\begin{table}[t]
\centering\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Case & Condition & Second vertex $i$ & Orthogonal & Rank\\
\midrule
(R) & maximum attained twice & the other maximum
  & yes & Cor.~\ref{cor:rank}(c)\\
(F) & forward flag $\ge0$ & flag changes sign at $i<H$
  & if $\kappa_1<\kappa_{i-1}$ & Cor.~\ref{cor:rank}(a)\\
(N) & both flags $<0$ & $i=H$ & yes
  & Cor.~\ref{cor:rank}(b), Prop.~\ref{prop:acute}\\
\bottomrule
\end{tabular}
\caption{The three constructions of a regular anchor. The fourth column says
whether the quadrilateral has perpendicular diagonals.}
\label{tab:cases}
\end{table}

\section{From half-lengths to polygons}\label{sec:setup}

Throughout, $n\ge3$, indices of vertices and edges lie in $\Zn$, and
$\kappa=(\kappa_i)_{i\in\Zn}$ is a \emph{profile} of prescribed curvatures.
Edge $i$ joins vertex $i$ to vertex $i+1$; it has length $\ell_i=2h_i$, and
$h_i$ is its \emph{half-length}. For $X,Y,W\in\C$ we write
$[X,Y,W]=\operatorname{Im}\bigl(\overline{(Y-X)}\,(W-X)\bigr)$ for twice the
signed area of the triangle $XYW$. Its \emph{signed Menger curvature}
\begin{equation}\label{eq:menger}
  M(X,Y,W)=\frac{2\,[X,Y,W]}{|X-Y|\,|Y-W|\,|W-X|}
\end{equation}
has absolute value the reciprocal circumradius, and it is positive for
counterclockwise triangles.

\begin{definition}\label{def:development}
Let $\kappa\in\R^n$, and let $D_\kappa$ be the open set of $h\in\R^n$ with
$|\kappa_ih_{i-1}|<1$ and $|\kappa_ih_i|<1$ for all $i$. For $h\in D_\kappa$
the \emph{turning angle} at vertex $i$ is
\begin{equation}\label{eq:turning-law}
  \theta_i=\arcsin(\kappa_ih_{i-1})+\arcsin(\kappa_ih_i).
\end{equation}
The \emph{headings} are $\psi_j=\theta_0+\theta_1+\dots+\theta_j$ for
$j\in\mathbb N$ (indices of $\theta$ read mod $n$), the \emph{developed
vertices} are
\begin{equation}\label{eq:vertices}
  P_0=0,\qquad P_k=\sum_{j=0}^{k-1}\ell_j\,e^{\ii\psi_j}\quad(k\in\mathbb N),
\end{equation}
and the \emph{closure gap} and \emph{total turn} are
\begin{equation}\label{eq:gap-turn}
  \Gap(\kappa,h)=P_n\in\C,
  \qquad
  \Turn(\kappa,h)=\sum_{i\in\Zn}\theta_i\in\R.
\end{equation}
For $\kappa>0$, $h$ is \emph{moderate} if $h_i>0$, $\kappa_ih_{i-1}<1$ and
$\kappa_ih_i<1$ for all $i$.
\end{definition}

Both $\Gap$ and $\Turn$ are real-analytic in $(\kappa,h)$ on the open set
where $h\in D_\kappa$, including where some $h_i$ vanish. For moderate $h$
and $\kappa>0$ both arcsines in~\eqref{eq:turning-law} lie in $(0,\pi/2)$, so
$\theta_i\in(0,\pi)$.

A polygon is \emph{coherent} if for every $i$ the triple
$P_{i-1},P_i,P_{i+1}$ is non-collinear and its circumcenter lies in
the open vertex cone
$\{P_i+s(P_{i-1}-P_i)+t(P_{i+1}-P_i):s,t>0\}$.

\begin{lemma}\label{lem:tangent-chord}
Let $\kappa>0$, let $h$ be moderate, and let $k\ge1$. Then
$M(P_{k-1},P_k,P_{k+1})=\kappa_k$, and the circumcenter of the triangle
$P_{k-1}P_kP_{k+1}$ lies in the open vertex cone at $P_k$.
\end{lemma}

\begin{proof}
Put $X=\arcsin(\kappa_kh_{k-1})$ and $Y=\arcsin(\kappa_kh_k)$. Both lie in
$(0,\pi/2)$, and $\theta_k=X+Y\in(0,\pi)$. The two edges at $P_k$ have lengths
$2\sin X/\kappa_k$ and $2\sin Y/\kappa_k$, and the polygon turns left by
$\theta_k$. So the triangle $P_{k-1}P_kP_{k+1}$ is counterclockwise, with angle
$\pi-X-Y$ at $P_k$. By the law of sines, a triangle with angles
$Y$, $\pi-X-Y$, $X$ inscribed in a circle of radius $1/\kappa_k$ has the same two
sides and the same angle between them, so it is congruent to ours. Hence the
circumradius is $1/\kappa_k$, and the angles at $P_{k-1}$ and $P_{k+1}$ are $Y$
and $X$.

The circumcenter $O$ of a triangle has barycentric coordinates proportional to
the sines of its doubled angles, and these add up to four times the product of
the sines of the angles. Therefore
\[
  O-P_k=\frac{\sin2Y\,(P_{k-1}-P_k)+\sin2X\,(P_{k+1}-P_k)}
  {4\sin X\,\sin Y\,\sin(X+Y)}.
\]
Both coefficients are positive, since $X$ and $Y$ are acute.
\end{proof}

If $\Gap(\kappa,h)=0$ and $\Turn(\kappa,h)=2\pi$, then $\psi_{j+n}=\psi_j+2\pi$,
so $\ell_{k+n}e^{\ii\psi_{k+n}}=\ell_ke^{\ii\psi_k}$ and, by induction,
$P_{k+n}=P_k$. The development then descends to a closed polygon
$(P_i)_{i\in\Zn}$.

\begin{definition}\label{def:realization}
Let $\kappa\in\R^n$ be positive. Half-lengths $h$ \emph{realize} $\kappa$ if
$h$ is moderate, $\Gap(\kappa,h)=0$ and $\Turn(\kappa,h)=2\pi$.
\end{definition}

\begin{proposition}\label{prop:convex}
If $h$ realizes $\kappa$, then $[P_a,P_{a+1},P_c]>0$ whenever
$c\notin\{a,a+1\}$. In particular the polygon $(P_i)_{i\in\Zn}$ is simple and
strictly convex.
\end{proposition}

\begin{proof}
Since every $\theta_i>0$ and $\psi_{j+n}=\psi_j+2\pi$, we have
$\psi_k<\psi_m<\psi_k+2\pi$ for $k<m<k+n$. Fix $k$. For $k\le j$,
\begin{equation}\label{eq:support}
  \operatorname{Im}\bigl(e^{-\ii\psi_k}(P_j-P_k)\bigr)
  =\sum_{m=k}^{j-1}\ell_m\sin(\psi_m-\psi_k),
\end{equation}
and the full sum over $k\le m<k+n$ vanishes. Let $k+1<j<k+n$.

If $\psi_{j-1}-\psi_k\le\pi$, every term in~\eqref{eq:support} is nonnegative,
and the term $m=k+1$ is $\ell_{k+1}\sin\theta_{k+1}>0$. Otherwise
$\psi_m-\psi_k\in(\pi,2\pi)$ for $j\le m<k+n$, and~\eqref{eq:support} equals
\[
  -\sum_{m=j}^{k+n-1}\ell_m\sin(\psi_m-\psi_k)>0 .
\]
Either way $[P_k,P_{k+1},P_j]>0$, so every vertex off an edge lies in the open
left half-plane of that edge. Two non-adjacent edges are then separated by the
line of one of them, and consecutive edges meet only in their common vertex.
\end{proof}

\subsection{Four-vertex windows and plateau extrema}

A window forces $n\ge4$ and, for $\kappa>0$, $c>0$.

\begin{lemma}\label{lem:dfv-plateau}
For $\kappa\in\R^n$ the following are equivalent:
\textup{(a)} $\kappa$ has a strict four-vertex window at some level $c$;
\textup{(b)} $\kappa$ has two distinct plateau maxima;
\textup{(c)} $\kappa$ has two distinct plateau minima.
\end{lemma}

\begin{proof}
(a)$\Rightarrow$(b),(c). On the integer interval $[i_4-n,i_2]$ the endpoints
are $<c<\kappa_{i_1}$, so a maximum of $\kappa$ on it is attained at an
interior point, and the maximal run of equal values through that point lies
strictly inside the interval. This is a plateau maximum in
$(i_4-n,i_2)$. The interval $[i_2,i_4]$ gives a disjoint one in
$(i_2,i_4)$. The plateau minima come from $[i_1,i_3]$ and $[i_3,i_1+n]$.

(b)$\Rightarrow$(a). Let $I_1=\{a,\dots,a+k\}$ and $I_2$ be disjoint
plateau maxima with values $v_1\le v_2$, and let $a+j$, $0\le j<n$, be
the initial point of $I_2$. Then $j>k$, and $j\ne k+1$, $j\ne n-1$, since
otherwise a strict drop at an end of $I_1$ would give $v_2<v_1$. For $c$
strictly between $\max(\kappa_{a-1},\kappa_{a+k+1})$ and $v_1$, the indices
$a<a+k+1<a+j<a+n-1$ form a window. Apply this to $-\kappa$ for (c).
\end{proof}

\begin{theorem}\label{thm:dfv-realizes}
Every positive profile with a strict four-vertex window has a realization.
\end{theorem}

The proof occupies Sections~\ref{sec:anchor}--\ref{sec:constructions} and ends
with Theorem~\ref{thm:anchors-exist}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Inversion $r\mapsto1/r$ exchanges plateau maxima and minima, so by
Lemma~\ref{lem:dfv-plateau} the profile $\kappa=1/r$ has a strict four-vertex
window. Let $h$ be a realization from Theorem~\ref{thm:dfv-realizes}, with
closed polygon $P$. It is simple and strictly convex by
Proposition~\ref{prop:convex}. By Lemma~\ref{lem:tangent-chord} and periodicity
it is coherent, and $M(P_{i-1},P_i,P_{i+1})=\kappa_i=1/r_i$ for every $i$.
\end{proof}

\section{Four active edges}\label{sec:anchor}

In this section $\kappa\in\R^n$ is a positive profile. We put all the length
on four edges and give the remaining edges length zero.

\subsection{The closing map}

\begin{definition}\label{def:frame}
A \emph{frame} is a choice of edges $0\le e_0<e_1<e_2<e_3\le n-1$. Its
\emph{readings} are the curvatures $s_j=\kappa_{e_j}$ and $f_j=\kappa_{e_j+1}$
$(j\in\Z/4)$ at the start and at the end of its edges. The edges $e_j$ are
\emph{active}, the other edges are \emph{dormant}. On the open set
$U=\{L\in\R^4:|s_jL_j|<1,\ |f_jL_j|<1\}$ put
$a_j=\arcsin(s_jL_j)$, $b_j=\arcsin(f_jL_j)$, define the \emph{block turns}
$\beta_j=b_{j-1}+a_j$ (indices mod $4$) and the \emph{closing map}
$\Ctrl=(\Ctrl_1,\Ctrl_2)\colon U\to\C\times\R$,
\begin{equation}\label{eq:controller}
  \Ctrl(L)=\Bigl(L_0+L_1e^{\ii\beta_1}+L_2e^{\ii(\beta_1+\beta_2)}
  +L_3e^{\ii(\beta_1+\beta_2+\beta_3)},\ \
  \beta_0+\beta_1+\beta_2+\beta_3-2\pi\Bigr).
\end{equation}
The \emph{extension by zero} $\iota\colon\R^4\to\R^n$ sets $(\iota L)_{e_j}=L_j$
and $(\iota L)_i=0$ for $i\notin\{e_0,\dots,e_3\}$.
\end{definition}

The map $\Ctrl$ is real-analytic on $U$, and $\iota(U)\subset D_\kappa$. In
the development of $\iota L$ the vertices $e_{j-1}+1,\dots,e_j$ of a block
coincide, and only the two outer readings $f_{j-1}$ and $s_j$ contribute to
the turn $\beta_j$ between the active edges $e_{j-1}$ and $e_j$.

\begin{proposition}\label{prop:slot}
For every $L\in U$, with $h=\iota L$,
\begin{equation}\label{eq:slot}
  \Gap(\kappa,h)=2\,e^{\ii\psi_{e_0}(h)}\,\Ctrl_1(L),\qquad
  \Turn(\kappa,h)-2\pi=\Ctrl_2(L).
\end{equation}
\end{proposition}

\begin{proof}
For $h\in D_\kappa$ let
$\gamma_e=\arcsin(\kappa_eh_e)+\arcsin(\kappa_{e+1}h_e)$. Regrouping the
arcsines of~\eqref{eq:turning-law} by edge gives $\Turn=\sum_e\gamma_e$, and
induction on $k$ gives
$\psi_k=\arcsin(\kappa_0h_{n-1})+\sum_{e<k}\gamma_e+\arcsin(\kappa_kh_k)$ for
$0\le k<n$. For $h=\iota L$ we have $\gamma_e=0$ for dormant $e$ and
$\gamma_{e_j}=a_j+b_j$. Hence $\Turn=\sum_j\beta_j$ and
$\psi_{e_j}-\psi_{e_0}=\sum_{i<j}(a_i+b_i)+a_j-a_0=\beta_1+\dots+\beta_j$, so
$\Gap=\sum_j2L_je^{\ii\psi_{e_j}}=2e^{\ii\psi_{e_0}}\Ctrl_1(L)$.
\end{proof}

\subsection{Regular anchors}

\begin{definition}\label{def:anchor}
A \emph{regular anchor} for $\kappa$ is a frame $e_0<\dots<e_3$ together with
$L\in\R^4$ such that
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item\label{it:anchor-pos} $L_j>0$, $s_jL_j<1$ and $f_jL_j<1$ for
  $j=0,\dots,3$;
\item\label{it:anchor-zero} $\Ctrl(L)=0$;
\item\label{it:anchor-reg} the derivative $D\Ctrl(L)\colon\R^4\to\C\times\R$
  is onto.
\end{enumerate}
\end{definition}

Condition~\ref{it:anchor-zero} says that the quadrilateral with half-sides
$L_j$ and exterior angles $\beta_j$ closes with total turn $2\pi$
(Figure~\ref{fig:method}(b)), and~\ref{it:anchor-reg} says that the $3\times4$
Jacobian has rank~$3$. The system depends only on $L$ and the eight readings.

\begin{theorem}\label{thm:anchor-realizes}
Let $\kappa^0>0$ admit a regular anchor $(e,\bar L)$. There are an open
neighbourhood $V\subset(0,\infty)^n$ of $\kappa^0$ and a $C^1$ map
$h\colon V\to\R^n$ such that $h(\kappa)$ realizes $\kappa$ for every
$\kappa\in V$. In particular $\kappa^0$ has a realization.
\end{theorem}

\begin{proof}
\textbf{Step 1: the active edges control closure.}
Let $\bar h=\iota\bar L$, let $\mathcal A=\{e_0,\dots,e_3\}$ and
$\mathcal Z=\Zn\setminus\mathcal A$, and let
\[
  G(\kappa,h)=(\Gap(\kappa,h),\Turn(\kappa,h)-2\pi),
\]
a real-analytic map on the open set $\{(\kappa,h):h\in D_\kappa\}$.
By~\ref{it:anchor-pos}, $\bar L\in U$, so $\bar h\in D_{\kappa^0}$, and
$G(\kappa^0,\bar h)=0$ by~\eqref{eq:slot} and~\ref{it:anchor-zero}. Write
$G_0=D_hG(\kappa^0,\bar h)$. By~\eqref{eq:slot},
$G(\kappa^0,\iota L)=(g\,\Ctrl_1(L),\Ctrl_2(L))$ with $g\ne0$. We differentiate
at $\bar L$; the derivative of $g$ drops out because $\Ctrl_1(\bar L)=0$:
\[
  G_0(\iota v)=\bigl(g(\bar L)\,D\Ctrl_1(\bar L)v,\ D\Ctrl_2(\bar L)v\bigr).
\]
By~\ref{it:anchor-reg}, $G_0$ maps $\R^{\mathcal A}$ onto $\C\times\R$.

\textbf{Step 2: opening the dormant edges.}
So there are $b\in\R^{\mathcal A}$ with $G_0b=-G_0\mathbf 1_{\mathcal Z}$ and a
linear map $N\colon\C\times\R\to\R^{\mathcal A}$ with $G_0N=\mathrm{id}$. Put
$v=\mathbf 1_{\mathcal Z}+b$ and
\[
  \widetilde G(\kappa,t,y)=G(\kappa,\bar h+tv+Ny)
  \qquad\text{for $(\kappa,t,y)$ near $(\kappa^0,0,0)$ in }
  \R^n\times\R\times(\C\times\R).
\]
Then $\widetilde G(\kappa^0,0,0)=0$ and
$D_y\widetilde G(\kappa^0,0,0)=\mathrm{id}$. The implicit function theorem gives
a $C^1$ map $y(\kappa,t)$ near $(\kappa^0,0)$ with $y(\kappa^0,0)=0$ and
$\widetilde G(\kappa,t,y(\kappa,t))=0$. Let
\[
  H(\kappa,t)=\bar h+tv+Ny(\kappa,t).
\]

\textbf{Step 3: positivity.}
Because $N$ takes values in $\R^{\mathcal A}$, the dormant entries are
$H_i(\kappa,t)=t$. At $(\kappa^0,0)$ the active entries of $H$ are
$\bar L_j>0$. The inequalities $\kappa_iH_{i-1}<1$ and $\kappa_iH_i<1$ hold
there strictly: they read $s_j\bar L_j<1$ or $f_j\bar L_j<1$ at the ends of an
active edge and $0<1$ otherwise. By continuity there are $t_0>0$ and an open
$V\ni\kappa^0$ in $(0,\infty)^n$ such that for all $\kappa\in V$ these
inequalities hold at $(\kappa,t_0)$ and all entries of $H(\kappa,t_0)$ are
positive. Then $h(\kappa)=H(\kappa,t_0)$ is $C^1$ in $\kappa$, moderate, and
satisfies $\Gap=0$, $\Turn=2\pi$.
\end{proof}

\subsection{Transport of anchors}

\begin{proposition}\label{prop:invariance}
If $\kappa>0$ admits a regular anchor, so do
\textup{(a)} $\lambda\kappa$ for $\lambda>0$;
\textup{(b)} the shift $\kappa(\cdot+a)$ for $a\in\Zn$;
\textup{(c)} the reflection $\kappa(-\,\cdot)$.
\end{proposition}

\begin{proof}
(a) Keep the frame and take $\bar L/\lambda$; all $\beta_j$ are unchanged and
$\Ctrl^{\lambda\kappa}(L)=(\lambda^{-1}\Ctrl_1^\kappa(\lambda L),\Ctrl_2^\kappa(\lambda L))$.
(b) Take $a=1$. If $e_0\ge1$, the frame $(e_j-1)_j$ has the same readings, and
$\bar L$ works. If $e_0=0$, take the frame $(e_1-1,e_2-1,e_3-1,n-1)$ and
$L'_j=L_{j+1}$ (indices mod $4$). Then $\beta'_j=\beta_{j+1}$ and, since
$\sum_j\beta_j=\Ctrl_2+2\pi$,
\[
  \Ctrl'(L')=\bigl(e^{-\ii\beta_1}\bigl(\Ctrl_1(L)+L_0(e^{\ii\Ctrl_2(L)}-1)\bigr),\
  \Ctrl_2(L)\bigr).
\]
(c) Edge $e$ of $\kappa$ is edge $-e-1$ of $\kappa'=\kappa(-\,\cdot)$,
traversed backwards. Take the frame $e'_j=n-1-e_{3-j}$, with $s'_j=f_{3-j}$,
$f'_j=s_{3-j}$, and $L'_j=L_{3-j}$. Then
$(\beta'_0,\dots,\beta'_3)=(\beta_0,\beta_3,\beta_2,\beta_1)$ and
$\Ctrl'(L')=\bigl(e^{\ii(\beta_1+\beta_2+\beta_3)}\,\overline{\Ctrl_1(L)},\
\Ctrl_2(L)\bigr)$.

In each case $\Ctrl'$ vanishes at the new point, and since $\Ctrl_1$ and
$\Ctrl_2$ vanish there, the derivatives of the prefactors drop out:
$D\Ctrl'$ is $D\Ctrl(\bar L)$ composed with a linear automorphism of
$\C\times\R$ (in~(b), $(z,s)\mapsto(e^{-\ii\bar\beta_1}(z+\ii\bar L_0s),s)$)
and a permutation of $\R^4$. Hence it is onto.
\end{proof}

The closing map depends on $\kappa$ only through the eight readings. So if
a frame $e$ for $\mu$ and a frame $e'$ for $\kappa$ have equal readings, a
regular anchor $(e,L)$ for $\mu$ gives the regular anchor $(e',L)$ for
$\kappa$, even if $\mu$ and $\kappa$ have different lengths.

\begin{lemma}\label{lem:constant-run}
Let $\kappa_a=\kappa_{a+1}$, and let $\mu$ be obtained from $\kappa$ by deleting
the entry $a$.
\textup{(i)} If $\kappa$ has a strict four-vertex window at level $c$, so has
$\mu$.
\textup{(ii)} If $\mu$ admits a regular anchor, so does $\kappa$.
\end{lemma}

\begin{proof}
(i) Consecutive indices of a window, and also $i_4$ and $i_1+n$, carry values on
opposite sides of $c$. So they are never $a$ and $a+1$ mod $n$. If a window
uses an index congruent to $a$, we may therefore replace it by the next index,
which has the same value, and the order is kept. The new window does not
use the entry $a$, so it survives the deletion.

(ii) Represent the deleted entry by $0\le a\le n-1$, and let $\tau$ be the
increasing map that sends the positions of $\mu$ to those of $\kappa$. Take the
frame $\tau(e_0)<\dots<\tau(e_3)$ and the same $L$. The start readings agree by
definition. The end readings agree because $\tau(e_j)+1$ and $\tau(e_j+1)$
either coincide or are $a$ and $a+1$.
\end{proof}

A word is \emph{adjacent-unequal} if $\kappa_i\ne\kappa_{i+1}$ for all $i$.

\subsection{Peaks, flags and the case split}\label{ss:split}

From now on $h$ and $l$ denote numbers, not half-lengths. For $0<l<1<h$,
$0<p<1$ and $0<t\le h$ put
\begin{equation}\label{eq:flag}
  \sigma(h,l)=\sqrt{\frac{1-l^2}{h^2-l^2}},\qquad
  \varphi(p,t,h,l)=\arcsin p+\arcsin\bigl(t\,\sigma(h,l)\bigr)
  -\arcsin\sigma(h,l)-\frac\pi2 .
\end{equation}
Here $\sigma\in(0,1)$,
$\sigma^2(h^2-l^2)=1-l^2$ and $h\sigma<1$, because
$(1-h^2\sigma^2)(h^2-l^2)=l^2(h^2-1)>0$; so $t\sigma\le h\sigma<1$ and all
arguments of $\arcsin$ lie in $(0,1)$.

A vertex $i$ is a \emph{strict local maximum} if
$\kappa_{i-1}<\kappa_i>\kappa_{i+1}$. For an index $H$, a vertex $K\ne H$ is a
\emph{highest secondary peak relative to $H$} if $K$ is a strict local
maximum and $\kappa_i\le\kappa_K$ for every strict local maximum $i\ne H$.

\begin{lemma}\label{lem:peak}
Let $\kappa$ be adjacent-unequal, let $0$ be a highest secondary peak relative
to $H$, and let $\kappa_0<\kappa_H$. Represent $H$ in $\{0,\dots,n-1\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H$ is the unique global maximum: $\kappa_i<\kappa_H$ for $i\ne H$.
\item $2\le H\le n-2$, and there is $a$ with $2\le a\le H$,
  $\kappa_{a-1}\le\kappa_0<\kappa_a$, and $\kappa$ strictly increasing on
  $\{a,\dots,H\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In an adjacent-unequal word every global maximum is a strict local maximum.

(a) If $G\ne H$ is a global maximum, then $\kappa_G\le\kappa_0<\kappa_H\le\kappa_G$.

(b) Since $\kappa_{\pm1}<\kappa_0<\kappa_H$, $H\notin\{1,n-1\}$. Let $a$ be the
least index in $\{1,\dots,H\}$ with $\kappa_j>\kappa_0$ for $a\le j\le H$; then
$a\ge2$ and $\kappa_{a-1}\le\kappa_0$. If $\kappa_j>\kappa_{j+1}$ for some
$a\le j<H$, the maximum of $\kappa$ on $\{a-1,\dots,j+1\}$ is at least
$\kappa_j>\kappa_0$ and is not attained at the ends, so it is attained at a
strict local maximum $i\ne H$ with $\kappa_i>\kappa_0$, which is impossible.
\end{proof}

Let now $\mu$ be positive and adjacent-unequal with $\mu_0=1$, and let $0$ be
a highest secondary peak relative to $H$ with $\mu_H>1$. By
Lemma~\ref{lem:peak}, $0<\mu_{\pm1}<1$ and $\mu_{H\pm1}<\mu_H$, so the
\emph{forward} and \emph{backward flags}
\[
  \varphi^+=\varphi(\mu_1,\mu_{H-1},\mu_H,\mu_{-1}),\qquad
  \varphi^-=\varphi(\mu_{-1},\mu_{H+1},\mu_H,\mu_1)
\]
are defined. The reflection $\mu'_i=\mu_{-i}$ has $0$ as a highest secondary
peak relative to $-H$, and its forward flag is $\varphi^-$.

\section{The equations for four lengths}\label{sec:system}

All three constructions use a frame $(0,\,i-1,\,i,\,n-1)$ with $\kappa_0=1$.
Writing $p=\kappa_1$, $t=\kappa_{i-1}$, $q=\kappa_i$, $h=\kappa_{i+1}$ and
$l=\kappa_{-1}$, its readings are
\begin{equation}\label{eq:readings}
  (s_0,s_1,s_2,s_3)=(1,t,q,l),\qquad (f_0,f_1,f_2,f_3)=(p,q,h,1).
\end{equation}
In this section $p,t,q,h,l>0$ are arbitrary, and $\Ctrl=\Ctrl_{p,t,q,h,l}$ is
the closing map~\eqref{eq:controller} with these readings. Its block turns are
\begin{align*}
  \beta_0&=\arcsin L_3+\arcsin L_0, & \beta_1&=\arcsin(pL_0)+\arcsin(tL_1),\\
  \beta_2&=\arcsin(qL_1)+\arcsin(qL_2), & \beta_3&=\arcsin(hL_2)+\arcsin(lL_3).
\end{align*}
At corners $0$ and $2$ the two readings are equal, to $1$ and to $q$; at corners
$1$ and $3$ they differ in general. Let $\Omega$ be the open set of
$L\in\R^4$ with $L_j>0$ and
\begin{equation}\label{eq:walls}
  L_0<1,\quad pL_0<1,\quad tL_1<1,\quad qL_1<1,\quad qL_2<1,\quad hL_2<1,
  \quad lL_3<1,\quad L_3<1 .
\end{equation}
This is condition~\ref{it:anchor-pos}. So a zero $L\in\Omega$ of $\Ctrl$ at
which $D\Ctrl(L)$ is onto is a regular anchor on every frame with
readings~\eqref{eq:readings}.

\subsection{Split coordinates}

For $L\in\Omega$ the \emph{split angles}
\[
  \alpha_0=\arcsin L_0,\quad \alpha_3=\arcsin L_3,\quad
  \gamma_1=\arcsin(qL_1),\quad \gamma_2=\arcsin(qL_2)
\]
lie in $(0,\pi/2)$, and $L=(\sin\alpha_0,\sin\gamma_1/q,\sin\gamma_2/q,\sin\alpha_3)$.
The turns are $S=\alpha_0+\alpha_3=\beta_0$, $T=\gamma_1+\gamma_2=\beta_2$ and
\[
  \beta_1=\arcsin(p\sin\alpha_0)+\arcsin(\tfrac tq\sin\gamma_1),\qquad
  \beta_3=\arcsin(\tfrac hq\sin\gamma_2)+\arcsin(l\sin\alpha_3).
\]
Put
\[
  \chi=\sin S-\frac{\sin T}{q},\qquad
  \varepsilon_1=\alpha_3+\gamma_2+\beta_1-\pi,\qquad
  \varepsilon_3=\alpha_0+\gamma_1+\beta_3-\pi,
\]
so that $\varepsilon_1+\varepsilon_3=\Ctrl_2$. Geometrically, $\chi=0$ says
that the diagonal between corners $1$ and $3$ is a common chord of the circles of
curvature $1$ and $q$ at corners $0$ and $2$. The equations
$\varepsilon_1=\varepsilon_3=0$ say that corners $1$ and $3$ have the angles that
these two circles prescribe.

\begin{lemma}[Closure identity]\label{lem:identity}
For $L\in\Omega$ let $\tau=\Ctrl_2(L)=\varepsilon_1+\varepsilon_3$. Then
\begin{equation}\label{eq:identity}
  \Ctrl_1(L)=e^{-\ii\alpha_3}\Bigl(\sin S-\frac{\sin T}{q}\,e^{\ii\varepsilon_1}\Bigr)
  +\sin\alpha_3\,e^{-\ii S}\bigl(e^{\ii\tau}-1\bigr).
\end{equation}
In particular, $\Ctrl(L)=0$ if and only if $\chi=\varepsilon_1=\varepsilon_3=0$.
\end{lemma}

\begin{proof}
By definition $\Ctrl_1(L)=\sin\alpha_0+\frac{\sin\gamma_1}qe^{\ii\beta_1}
+\frac{\sin\gamma_2}qe^{\ii(\beta_1+T)}+\sin\alpha_3\,e^{\ii(\beta_1+T+\beta_3)}$.
We use $\sin x+\sin y\,e^{\pm\ii(x+y)}=\sin(x+y)\,e^{\pm\ii y}$. With
$(x,y)=(\gamma_1,\gamma_2)$ and $\beta_1+\gamma_2=\varepsilon_1-\alpha_3+\pi$,
\[
  \tfrac{e^{\ii\beta_1}}{q}\bigl(\sin\gamma_1+\sin\gamma_2\,e^{\ii T}\bigr)
  =\tfrac{\sin T}{q}e^{\ii(\beta_1+\gamma_2)}
  =-\tfrac{\sin T}{q}\,e^{-\ii\alpha_3}e^{\ii\varepsilon_1}.
\]
Since $\beta_1+T+\beta_3=\tau+2\pi-S$, the last term is
$\sin\alpha_3\,e^{-\ii S}+\sin\alpha_3\,e^{-\ii S}(e^{\ii\tau}-1)$, and
$\sin\alpha_0+\sin\alpha_3\,e^{-\ii S}=\sin S\,e^{-\ii\alpha_3}$. Adding up
gives~\eqref{eq:identity}.

If $\chi=\varepsilon_1=\varepsilon_3=0$, then $\tau=0$ and
$\Ctrl_1(L)=e^{-\ii\alpha_3}\chi=0$. Conversely, if $\Ctrl(L)=0$, then $\sin S=\frac{\sin T}{q}e^{\ii\varepsilon_1}$.
Here $\sin T>0$, and $\varepsilon_1\in(-\pi,\pi)$ because
$\alpha_3,\gamma_2\in(0,\pi/2)$ and $\beta_1\in(0,\pi)$. The imaginary part
gives $\varepsilon_1=0$, the real part $\chi=0$, and
$\varepsilon_3=\tau-\varepsilon_1=0$.
\end{proof}

\subsection{Rank}

For $a>0$ and $z\in(0,\pi/2)$ with $a\sin z<1$ let
$\varsigma_a(z)=\frac{d}{dz}\arcsin(a\sin z)=a\cos z/\sqrt{1-a^2\sin^2z}>0$.
Since $a^2\cos^2z-(1-a^2\sin^2z)=a^2-1$,
\begin{equation}\label{eq:slope}
  \varsigma_a(z)<1\ \text{ if } a<1,\qquad
  \varsigma_a(z)>1\ \text{ if } a>1 .
\end{equation}
For $L\in\Omega$ put
\[
  A=1-\varsigma_p(\alpha_0),\quad B=1-\varsigma_l(\alpha_3),\quad
  C=1-\varsigma_{t/q}(\gamma_1),\quad D=1-\varsigma_{h/q}(\gamma_2).
\]
They are the derivatives of the defects $z-\arcsin(a\sin z)$, and $D<1$.

\begin{lemma}\label{lem:rank}
Let $0<p<1$, $0<l<1$, $q\ge1$, $0<t<q$ and $h>0$, and let $L\in\Omega$ with
$\Ctrl(L)=0$. Then $A,B,C\in(0,1)$, $S+T>\pi$ and $\cos S<0$. If $D\Ctrl(L)$
is not onto, then
\begin{equation}\label{eq:minors}
  AD=BC\qquad\text{and}\qquad
  \cos S\,(A+B-AD)+\tfrac{\cos T}{q}\,(A+B-AB)=0 .
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:slope}, $A,B,C\in(0,1)$. By Lemma~\ref{lem:identity},
$\chi=\varepsilon_1=\varepsilon_3=0$. Now $\varepsilon_1=0$ reads
\[
  S+T-\pi=\bigl(\alpha_0-\arcsin(p\sin\alpha_0)\bigr)
  +\bigl(\gamma_1-\arcsin(\tfrac tq\sin\gamma_1)\bigr)>0 .
\]
If $S\le\pi/2$, then $0<\pi-T<S\le\pi/2$ gives
$\sin T<\sin S=\sin T/q\le\sin T$. So $S\in(\pi/2,\pi)$.

We use two charts near the split angles of $L$: in chart~I the coordinates are
$(S,\alpha_0,\gamma_1)$ with $T$ fixed ($\alpha_3=S-\alpha_0$,
$\gamma_2=T-\gamma_1$), in chart~II they are $(S,\alpha_0,T)$ with $\gamma_1$
fixed. In each chart, $x\mapsto L(x)=(\sin\alpha_0,\sin\gamma_1/q,\sin\gamma_2/q,\sin\alpha_3)$
is smooth with values in $\Omega$ near $x$, and if
$D(\Ctrl\circ L)(x)=D\Ctrl(L)\circ DL(x)$ is onto, so is $D\Ctrl(L)$. Since
$\chi=\varepsilon_1=\tau=0$ at $x$, differentiating~\eqref{eq:identity} kills
every term with an undifferentiated vanishing factor:
\begin{gather*}
  D(\Ctrl\circ L)=\Lambda\circ D(\chi,\varepsilon_1,\varepsilon_3),\\
  \Lambda(x_0,x_1,x_2)=\Bigl(e^{-\ii\alpha_3}\bigl(x_0-\ii\tfrac{\sin T}{q}x_1\bigr)
  +\ii\sin\alpha_3\,e^{-\ii S}(x_1+x_2),\ x_1+x_2\Bigr).
\end{gather*}
$\Lambda\colon\R^3\to\C\times\R$ is injective (if it vanishes, $x_1+x_2=0$, then
$x_0=x_1=0$), hence bijective. So $D\Ctrl(L)$ is onto as soon as the Jacobian
of $(\chi,\varepsilon_1,\varepsilon_3)$ in either chart is invertible. Since
$\varepsilon_1=S+T-\pi-\operatorname{def}_p(\alpha_0)-\operatorname{def}_{t/q}(\gamma_1)$
and
$\varepsilon_3=S+T-\pi-\operatorname{def}_l(\alpha_3)-\operatorname{def}_{h/q}(\gamma_2)$
with $\operatorname{def}_a(z)=z-\arcsin(a\sin z)$, these Jacobians are
\[
  J_{\mathrm I}=\begin{pmatrix}\cos S&0&0\\ 1&-A&-C\\ 1-B&B&D\end{pmatrix},
  \qquad
  J_{\mathrm{II}}=\begin{pmatrix}\cos S&0&-\frac{\cos T}{q}\\ 1&-A&1\\ 1-B&B&1-D\end{pmatrix},
\]
with $\det J_{\mathrm I}=\cos S\,(BC-AD)$ and
$\det J_{\mathrm{II}}=-\cos S\,(A+B-AD)-\frac{\cos T}{q}(A+B-AB)$. As
$\cos S\ne0$, rank loss forces~\eqref{eq:minors}.
\end{proof}

\begin{corollary}\label{cor:rank}
Under the hypotheses of Lemma~\ref{lem:rank}, $D\Ctrl(L)$ is onto in each of
the following cases:
\textup{(a)} $h>q$;
\textup{(b)} $T\ge\pi/2$;
\textup{(c)} $q=1$.
\end{corollary}

\begin{proof}
(a) By~\eqref{eq:slope}, $D<0$, so $BC>0>AD$.
(b) $A+B-AD=B+A(1-D)>0$, $A+B-AB=A+B(1-A)>0$, $\cos S<0$ and $\cos T\le0$, so
the second expression in~\eqref{eq:minors} is negative.
(c) Now $\sin S=\sin T$ and $S+T>\pi$. If $T<\pi/2$, then $0<\pi-S<T<\pi/2$
gives $\sin S<\sin T$. So $T\ge\pi/2$, and (b) applies.
\end{proof}

The remaining case, $h<q$ and $T<\pi/2$, is only needed for the orthogonal
quadrilaterals of Section~\ref{ss:orthogonal}, where it is settled by an
elimination.

\begin{proposition}\label{prop:acute}
Let $0<p,l<1<q$, $0<t,h<q$, and $0<u,v<1$. If $L=\hat L(u,v)$
\textup{(}see~\eqref{eq:core}\textup{)} lies in $\Omega$, $\Ctrl(L)=0$ and
$T<\pi/2$, then $D\Ctrl(L)$ is onto.
\end{proposition}

The proof is in Appendix~\ref{sec:elimination}.

\subsection{Orthogonal quadrilaterals}\label{ss:orthogonal}

For $q\ge1$ and $u,v\in[0,1]$ with $uv<q$ put $\Delta=q^2-u^2v^2>0$ and
\begin{equation}\label{eq:core}
  \hat L(u,v)=\Delta^{-1/2}\Bigl(\sqrt{q^2-v^2},\ \sqrt{1-v^2},\
  \sqrt{1-u^2},\ \sqrt{q^2-u^2}\Bigr).
\end{equation}
Given $p,t,h,l$, the \emph{residuals} are, where defined,
\begin{align*}
  \rho_1(u,v)&=\arcsin(p\hat L_0)+\arcsin(t\hat L_1)-\arcsin(u\hat L_0)-\arcsin(u\hat L_1),\\
  \rho_3(u,v)&=\arcsin(h\hat L_2)+\arcsin(l\hat L_3)-\arcsin(v\hat L_2)-\arcsin(v\hat L_3).
\end{align*}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.75,every node/.style={font=\footnotesize}]
\definecolor{arcA}{RGB}{43,102,166}
\definecolor{arcB}{RGB}{204,112,32}
\coordinate (z0) at (1.794,0); \coordinate (z1) at (0,.4215);
\coordinate (z2) at (-.8119,0); \coordinate (z3) at (0,-.756);
\draw[arcA] (.808,-.1673) circle[radius=1];
\draw[arcB] (-.2097,-.1673) circle[radius=.625];
\draw[gray,densely dashed] (z0)--(z2) (z1)--(z3);
\draw[line width=.9pt] (z0)--(z1)--(z2)--(z3)--cycle;
\foreach \p in {z0,z1,z2,z3} \fill (\p) circle[radius=.7pt];
\node[right=2pt] at (z0) {$z_0$}; \node[above=1.5pt] at (z1) {$z_1$};
\node[left=2pt] at (z2) {$z_2$}; \node[below=2pt] at (z3) {$z_3$};
\node[above right=-1pt] at (.80,.23) {$2\hat L_0$};
\node[below right=-1.5pt] at (-.98,.42) {$2\hat L_1$};
\node at (-.52,-.50) {$2\hat L_2$};
\node at (.98,-.52) {$2\hat L_3$};
\node[arcA] at (2.05,-.85) {curvature $1$};
\node[arcB] at (-1.2,-.72) {curvature $q$};
\end{tikzpicture}
\caption{The orthogonal quadrilateral of Lemma~\ref{lem:core} for $q=1.6$,
$u=0.5$, $v=0.7$, with the circles through $z_3,z_0,z_1$ and $z_1,z_2,z_3$. The
circles at $z_1$ and $z_3$ have curvatures $u$ and $v$.}
\label{fig:orthogonal}
\end{figure}

\begin{lemma}[Orthogonal quadrilaterals]\label{lem:core}
Let $q\ge1$ and write $\hat L=\hat L(u,v)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\hat L_0^2+(v\hat L_2)^2=\hat L_3^2+(u\hat L_1)^2=(q\hat L_1)^2+(v\hat L_3)^2
  =(q\hat L_2)^2+(u\hat L_0)^2=1$.
\item Let $0<u,v<1$. The points $z_0=2\hat L_0\hat L_3$,
  $z_1=2\ii u\hat L_0\hat L_1$, $z_2=-2q\hat L_1\hat L_2$,
  $z_3=-2\ii v\hat L_2\hat L_3$ form a convex quadrilateral with perpendicular
  diagonals and sides $|z_{j+1}-z_j|=2\hat L_j$, the circle through
  $z_{j-1},z_j,z_{j+1}$ has curvature $k_j$, where $(k_0,\dots,k_3)=(1,u,q,v)$,
  and the exterior angle at $z_j$ is
  $\arcsin(k_j\hat L_{j-1})+\arcsin(k_j\hat L_j)$ (Figure~\ref{fig:orthogonal}). The closing map with readings
  $(1,u,q,v)$, $(u,q,v,1)$ vanishes at $\hat L$.
\item If $0<u,v<1$, $\hat L\in\Omega$ and $\rho_1(u,v)=\rho_3(u,v)=0$, then
  $\Ctrl(\hat L)=0$.
\item $\hat L(v,u)$ is $\hat L(u,v)$ in reverse order, so $\rho_3(u,v)$ equals
  $\rho_1(v,u)$ computed with $(p,t)$ replaced by $(l,h)$.
\item Let $q>1$ and $0<p,l<1$. Where defined,
  $\rho_1(0,v)=\arcsin(p\hat L_0)+\arcsin(t\hat L_1)$ with $\hat L_0>0$; on the
  face $v=1$, $\hat L_1=0$, $\hat L_0>0$, and $\rho_1(u,1)$ has the sign of
  $p-u$; and at the corner $(1,l)$, $\hat L_0=1$, $\hat L_1=\sigma(q,l)$ and
  $\rho_1(1,l)=\varphi(p,t,q,l)$ if $t\le q$. By \textup{(iv)},
  $\rho_3(u,0)=\arcsin(h\hat L_2)+\arcsin(l\hat L_3)$ with $\hat L_3>0$,
  $\rho_3(1,v)$ has the sign of $l-v$, $\rho_3(1,1)=\arcsin l-\pi/2$, and
  $\rho_3(p,1)=\arcsin l+\arcsin(h\sigma(q,p))-\arcsin\sigma(q,p)-\pi/2$, which
  is $\varphi(l,h,q,p)$ if $h\le q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each sum is $\Delta^{-1}$ times $q^2-v^2+v^2(1-u^2)$,
$q^2-u^2+u^2(1-v^2)$, $q^2(1-v^2)+v^2(q^2-u^2)$ or
$q^2(1-u^2)+u^2(q^2-v^2)$, all equal to $\Delta$.

(ii) Here $\hat L>0$. The $z_j$ lie on the four half-axes in counterclockwise
order, so they form a convex quadrilateral whose diagonals meet at $0$. By
Pythagoras and~(i), $|z_1-z_0|^2=4\hat L_0^2(\hat L_3^2+u^2\hat L_1^2)=4\hat L_0^2$,
and likewise for the other sides. In the triangle $z_{j-1}z_jz_{j+1}$ the
neighbours $z_{j\pm1}$ lie on one axis on opposite sides of $0$ and $z_j$ on
the other axis, so the foot of the altitude from $z_j$ is $0$, strictly
between $z_{j-1}$ and $z_{j+1}$, and both base angles are acute. The area is
$\frac12|z_{j+1}-z_{j-1}|\,|z_j|$, so the circumradius is
$|z_j-z_{j-1}|\,|z_{j+1}-z_j|/(2|z_j|)=1/k_j$ (for $j=1$:
$4\hat L_0\hat L_1/(4u\hat L_0\hat L_1)$). By the law of sines the base angle
at $z_{j+1}$ has sine $\frac{k_j}{2}|z_j-z_{j-1}|=k_j\hat L_{j-1}$, so it equals
$\arcsin(k_j\hat L_{j-1})$; likewise the base angle at $z_{j-1}$ is
$\arcsin(k_j\hat L_j)$. The exterior angle at $z_j$ is $\pi$ minus the
interior angle, that is, the sum of the two base angles. In particular
the inequalities $k_j\hat L_{j-1},k_j\hat L_j<1$ hold. Hence the
turning law~\eqref{eq:turning-law} for the profile $k$ with half-lengths
$\hat L$ returns the exterior angles, which sum to $2\pi$, and the development
reproduces the sides of the quadrilateral up to a rotation, so it closes. By
Proposition~\ref{prop:slot} with $n=4$ and no dormant edges, the closing map
vanishes at $\hat L$.

(iii) The turns $\beta_0,\beta_2$ of $\Ctrl$ at $\hat L$ are those of
the closing map in~(ii), and $\rho_1,\rho_3$ are the differences of the turns
$\beta_1,\beta_3$. So $\Ctrl(\hat L)$ is the vanishing value in~(ii).

(iv) Both claims are immediate from~\eqref{eq:core}, since $\Delta$ is
symmetric.

(v) At $u=0$ the subtracted terms vanish. At $v=1$,
$\hat L=\bigl(a,0,\sqrt{1-u^2}/\sqrt{q^2-u^2},1\bigr)$ with
$a=\sqrt{q^2-1}/\sqrt{q^2-u^2}>0$, so
$\rho_1(u,1)=\arcsin(pa)-\arcsin(ua)$. At $(1,l)$, $\Delta=q^2-l^2$, and the
formula follows from~\eqref{eq:flag}. The rest follows from~(iv) and
$\hat L(1,1)=(1,0,0,1)$.
\end{proof}

\subsection{A two-dimensional intermediate value lemma}

\begin{lemma}\label{lem:crossed}
Let $F,G$ be continuous on $Q=[u_1,u_2]\times[v_1,v_2]$, and suppose:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $F(u_1,v)>0$ and $G(u,v_1)>0$ for all $u,v$;
\item if $G(u_2,v)=0$ then $F(u_2,v)<0$, and if $F(u,v_2)=0$ then $G(u,v_2)<0$;
\item $G(u_2,v_2)<0$.
\end{enumerate}
Then $F$ and $G$ have a common zero in the interior of $Q$.
\end{lemma}

\begin{proof}
Let $c_1$ and $c_2$ be the nearest-point retractions of $\R$ onto $[u_1,u_2]$ and $[v_1,v_2]$,
and $R(u,v)=\bigl(u-c_1(u+F),\,v-c_2(v+G)\bigr)$. Then $R_1\le0$ on $u=u_1$,
$R_1\ge0$ on $u=u_2$, $R_2\le0$ on $v=v_1$ and $R_2\ge0$ on $v=v_2$, so by the
Poincar\'e--Miranda theorem $R(z)=0$ for some $z=(u,v)\in Q$. If $u=u_1$, then
$F(z)\le0$, contradicting~(1); so $u>u_1$, and likewise $v>v_1$. If $u=u_2$,
then $F(z)\ge0$; if also $v=v_2$, then $G(z)\ge0$, contradicting~(3), and if
$v<v_2$, then $G(z)=0$, contradicting~(2). If $v=v_2$ and $u<u_2$, then
$F(z)=0$ and $G(z)\ge0$, contradicting~(2). So $z$ is interior, and there
$F(z)=G(z)=0$.
\end{proof}

\section{Existence of anchors}\label{sec:constructions}

We construct regular anchors in the three cases of Table~\ref{tab:cases} and then
combine them. In the three propositions (R), (F) and (N), $\mu$ is a positive
adjacent-unequal word with $\mu_0=1$, and $\Zn$ is identified with
$\{0,\dots,n-1\}$.

\subsection{A repeated maximum}

\begin{proposition}[Case (R)]\label{prop:R}
If $\mu\le1$ and $\mu_J=1$ for some $J\ne0$, then $\mu$ has a regular anchor
on the frame $(0,J-1,J,n-1)$.
\end{proposition}

\begin{proof}
Adjacent inequality gives $2\le J\le n-2$, so the frame is valid.
Its readings are~\eqref{eq:readings} with $q=1$ and
$p=\mu_1$, $t=\mu_{J-1}$, $h=\mu_{J+1}$, $l=\mu_{-1}$, which lie in $(0,1)$
because they are at most $1$ and adjacent to a reading equal to $1$. For
$u,v\in(0,1)$ the orthogonal quadrilateral with $q=1$ has
$\hat L=(\lambda,\lambda,\lambda',\lambda')$ with
$\lambda=\sqrt{1-v^2}/\sqrt{1-u^2v^2}$ and $\lambda'=\sqrt{1-u^2}/\sqrt{1-u^2v^2}$
in $(0,1)$, and
\[
  \rho_1=\arcsin(p\lambda)+\arcsin(t\lambda)-2\arcsin(u\lambda),\qquad
  \rho_3=\arcsin(h\lambda')+\arcsin(l\lambda')-2\arcsin(v\lambda').
\]
Let
$a=\frac12\min(p,t,h,l)$ and $b=\frac12(1+\max(p,t,h,l))$, so
$0<a<p,t,h,l<b<1$. Since $\arcsin$ is increasing, $\rho_1>0$ on $u=a$,
$\rho_1<0$ on $u=b$, $\rho_3>0$ on $v=a$ and $\rho_3<0$ on $v=b$. By the
Poincar\'e--Miranda theorem, applied to $(-\rho_1,-\rho_3)$ on $[a,b]^2$, there
is a common zero $(u,v)\in(0,1)^2$. All entries of $\hat L(u,v)$ and all of
$p,t,h,l$ are less than $1$, so $\hat L\in\Omega$, and $\Ctrl(\hat L)=0$ by
Lemma~\ref{lem:core}(iii). Corollary~\ref{cor:rank}(c) gives the rank.
\end{proof}

\subsection{Forward flag nonnegative}

\begin{proposition}[Case (F)]\label{prop:F}
Let $0$ be a highest secondary peak relative to $H$, $\mu_H>1$ and
$\varphi^+\ge0$. Then $\mu$ has a regular anchor on a frame $(0,i-1,i,n-1)$
with $2\le i<H$.
\end{proposition}

\begin{proof}[Choice of the frame]
Let $p=\mu_1$ and $l=\mu_{-1}$, both in $(0,1)$, and let $a$ be as in
Lemma~\ref{lem:peak}(b). For $a-1\le j\le H-1$ we have
$\mu_j\le\mu_{j+1}$ and $\mu_{j+1}>1$, so $\varphi(p,\mu_j,\mu_{j+1},l)$ is
defined, and it is nonnegative for $j=H-1$. Let $i$ be the least such $j$ with
$\varphi(p,\mu_j,\mu_{j+1},l)\ge0$. For $j=a-1$ the flag is negative: with
$\sigma=\sigma(\mu_a,l)$, $\mu_{a-1}\le1$ gives
$\arcsin(\mu_{a-1}\sigma)\le\arcsin\sigma$, and $\arcsin p<\pi/2$. So
$i\ne a-1$. So $a\le i<H$, and with
\[
  t=\mu_{i-1},\quad q=\mu_i,\quad h=\mu_{i+1}
\]
we have $0<t<q$, $1<q<h$ and
\begin{equation}\label{eq:transition}
  \varphi(p,q,h,l)\ \ge\ 0\ >\ \varphi(p,t,q,l).
\end{equation}
Since $2\le a\le i$ and $i+1\le H\le n-2$, $(0,i-1,i,n-1)$ is a frame with
readings~\eqref{eq:readings}. By
Corollary~\ref{cor:rank}(a), every zero of $\Ctrl$ in $\Omega$ is regular.
If $t\le p$, then $pt<1$ and Proposition~\ref{prop:chart} below gives a zero;
if $t>p$, Proposition~\ref{prop:ordered} does.
\end{proof}

\begin{lemma}\label{lem:flag}
Let $0<p<1$, $0<l<1<q<h$, $\sigma=\sigma(h,l)$ and $\varphi(p,q,h,l)\ge0$.
Then
\textup{(a)} $\sigma<p$ and $\sqrt{1-p^2}\sqrt{1-\sigma^2}\le(q-p)\sigma$;
\textup{(b)} $pq>1$;
\textup{(c)} $(1-p^2)(h^2-1)\le(1-l^2)(q-p)^2$.
\end{lemma}

\begin{proof}
(a) As $q\sigma<h\sigma<1$, $\arcsin(q\sigma)<\pi/2$, and the flag gives
$\arcsin\sigma<\arcsin p$. The angle $\pi/2-\arcsin p+\arcsin\sigma$ then lies
in $(0,\pi/2)$ and is at most $\arcsin(q\sigma)$; take sines.
(b) From $\sigma<p$, $\sqrt{1-p^2}\,\sigma<p\sqrt{1-\sigma^2}$, so by~(a)
$p(q-p)\sigma\ge p\sqrt{1-p^2}\sqrt{1-\sigma^2}>(1-p^2)\sigma$.
(c) Square~(a) and multiply by $h^2-l^2$, using $\sigma^2(h^2-l^2)=1-l^2$ and
$(1-\sigma^2)(h^2-l^2)=h^2-1$.
\end{proof}

\subsubsection*{The case $t>p$: orthogonal quadrilaterals}

Let $0<p<t<q$, $p<1$, $0<l<1<q<h$, and assume~\eqref{eq:transition}.
Put $\bar p=\sqrt{1-p^2}$ and $a_*=\sqrt{(h^2-1)/(1-l^2)}$. Since $q>1>p$,
Lemma~\ref{lem:flag}(c) says $p+\bar pa_*\le q$. As $\sigma(h,l)<p$ and
$\sigma(h,l)^2(1+a_*^2)=1$, we get $\bar p<pa_*$; also $a_*^2\ge h^2-1$. Hence
\[
  (p+\bar pa_*)^2-h^2\bar p^2-p^2=\bar p^2(a_*^2-h^2)+2p\bar pa_*
  >\bar p^2(a_*^2-h^2+2)>0 ,
\]
that is,
\begin{equation}\label{eq:hbase}
  q^2-h^2+p^2(h^2-1)>0 .
\end{equation}

\begin{proposition}\label{prop:ordered}
If $0<p<t<q$, $p<1$, $0<l<1<q<h$ and~\eqref{eq:transition} holds, then
$\Ctrl$ has a zero in $\Omega$.
\end{proposition}

\begin{proof}
For $u,v\in[0,1]$ we have the identities
\begin{align*}
  q^2-u^2v^2-t^2(1-v^2)&=q^2-t^2+v^2(t^2-u^2),\\
  q^2-u^2v^2-h^2(1-u^2)&=\bigl(q^2-h^2+p^2(h^2-1)\bigr)+(u^2-p^2)(h^2-v^2)+p^2(1-v^2).
\end{align*}
The first is positive (if $u>t$ it is at least $q^2-u^2$), so
$t\hat L_1<1$ on $[0,1]^2$. By~\eqref{eq:hbase} there is $p'\in(0,p)$ with
$(p^2-p'^2)h^2<q^2-h^2+p^2(h^2-1)$, and then the second is positive for
$u\ge p'$, so $h\hat L_2<1$ on $[p',1]\times[0,1]$.

Fix $l'\in(0,l)$ and apply Lemma~\ref{lem:crossed} to $F=\rho_1$, $G=\rho_3$
on $Q=[p',1]\times[l',1]$. Both are continuous on $Q$, since all arguments of
$\arcsin$ lie in $[0,1]$ by Lemma~\ref{lem:core}(i) and the two bounds just
proved. On $u=p'$,
\[
  \rho_1=\bigl(\arcsin(p\hat L_0)-\arcsin(p'\hat L_0)\bigr)
  +\bigl(\arcsin(t\hat L_1)-\arcsin(p'\hat L_1)\bigr)>0
\]
since $\hat L_0>0$ and $p'<p<t$. On $v=l'$, likewise $\rho_3>0$ since
$\hat L_3>0$ and $l'<l<h$. By Lemma~\ref{lem:core}(v), $\rho_3(1,v)=0$ only
for $v=l$, where $\rho_1(1,l)=\varphi(p,t,q,l)<0$ by~\eqref{eq:transition};
$\rho_1(u,1)=0$ only for $u=p$, where $\rho_3(p,1)<0$ by
Lemma~\ref{lem:topleft}; and $\rho_3(1,1)=\arcsin l-\pi/2<0$. So there is a
common zero $(u,v)$ in the interior of $Q$. There $\hat L>0$,
$\hat L_0,\hat L_3,q\hat L_1,q\hat L_2<1$ by Lemma~\ref{lem:core}(i), hence
$p\hat L_0,l\hat L_3<1$, and $t\hat L_1,h\hat L_2<1$ were shown above. So
$\hat L\in\Omega$ and $\Ctrl(\hat L)=0$ by Lemma~\ref{lem:core}(iii).
\end{proof}

\begin{lemma}\label{lem:topleft}
Under the hypotheses of Proposition~\ref{prop:ordered}, with
$\sigma_p=\sigma(q,p)$, we have $h\sigma_p<1$ and
$\rho_3(p,1)=\arcsin l+\arcsin(h\sigma_p)-\arcsin\sigma_p-\pi/2<0$.
\end{lemma}

\begin{proof}
The function $g(x)=\arcsin(hx)-\arcsin x$ is strictly increasing on
$[0,1/h]$, because $h/\sqrt{1-h^2x^2}>1/\sqrt{1-x^2}$. By~\eqref{eq:hbase},
$h^2\sigma_p^2(q^2-p^2)=h^2(1-p^2)<q^2-p^2$, so $\sigma_p<1/h$. If $hl\le1$,
then $g(\sigma_p)<g(1/h)=\frac\pi2-\arcsin\frac1h\le\frac\pi2-\arcsin l$. If
$hl>1$, put $d_0=h^2+1-2hl>0$ and $x_0=\sqrt{(1-l^2)/d_0}$. Then
$d_0(1-h^2x_0^2)=(hl-1)^2$ and $d_0(1-x_0^2)=(h-l)^2$, so $x_0<1/h$,
$0<g(x_0)<g(1/h)<\frac\pi2$ and
$\cos g(x_0)=\bigl((hl-1)(h-l)+h(1-l^2)\bigr)/d_0=l$, that is,
$g(x_0)=\frac\pi2-\arcsin l$. Finally $\sigma_p<x_0$: using
$(1-l^2)a_*^2=h^2-1$,
\[
  (1-l^2)\bigl((p+\bar pa_*)^2-p^2\bigr)-\bar p^2d_0=2(1-l^2)p\bar pa_*+2\bar p^2(hl-1)>0,
\]
and $(p+\bar pa_*)^2\le q^2$ gives $\bar p^2d_0<(1-l^2)(q^2-p^2)$, that is,
$\sigma_p^2<x_0^2$.
\end{proof}

\subsubsection*{The case $pt<1$: a curve of solutions}

\begin{proposition}\label{prop:chart}
Let $0<p<1$, $0<l<1<q<h$, $t>0$, $pt<1$ and $\varphi(p,q,h,l)\ge0$. Then
$\Ctrl$ has a zero in $\Omega$.
\end{proposition}

By Lemma~\ref{lem:flag}(b), $pq>1>pt$, so $t<q$. The chart solves $\chi=0$
and $\varepsilon_1=0$ for $(\alpha_3,\gamma_2)$ given $(\alpha_0,\gamma_1)$. For
$(\alpha_0,\gamma_1)\in\R^2$ we read $\chi$ and $\varepsilon_1$ as functions of the
angles, and let
$\beta_1=\arcsin(p\sin\alpha_0)+\arcsin(\frac tq\sin\gamma_1)$ and
\[
  X=q\cos(\beta_1-\alpha_0)-\cos\gamma_1,\qquad Y=\sin\gamma_1-q\sin(\beta_1-\alpha_0).
\]
For every $\gamma_2$, putting $\alpha_3=\pi-\gamma_2-\beta_1$ (that is,
$\varepsilon_1=0$) gives $q\chi=X\sin\gamma_2-Y\cos\gamma_2$, by expanding
$\sin(\gamma_2+\beta_1-\alpha_0)$. Where $X>0$ let $\hat\gamma_2=\arctan(Y/X)$
and $\hat\alpha_3=\pi-\hat\gamma_2-\beta_1$, so that $\chi=\varepsilon_1=0$.
Let $\mathcal W$ be the open set where $X>0$, $Y>0$,
$0<\hat\alpha_3<\pi/2$ and $\frac hq\sin\hat\gamma_2<1$, and on $\mathcal W$ let
\[
  \mathcal E(\alpha_0,\gamma_1)=\alpha_0+\gamma_1+\arcsin\bigl(\tfrac hq\sin\hat\gamma_2\bigr)
  +\arcsin(l\sin\hat\alpha_3)-\pi
\]
be the value of $\varepsilon_3$. It is continuous, and by
Lemma~\ref{lem:identity} every zero of $\mathcal E$ in
$\mathcal W\cap(0,\pi/2)^2$ gives the zero
$(\sin\alpha_0,\sin\gamma_1/q,\sin\hat\gamma_2/q,\sin\hat\alpha_3)\in\Omega$ of
$\Ctrl$ (here $\hat\gamma_2\in(0,\pi/2)$, and $t<q$).

\emph{The side $\alpha_0=\pi/2$.} There
$\beta_1=\arcsin p+\arcsin(\frac tq\sin\gamma_1)$, and for $\gamma_1\in[0,\pi/2]$
\begin{align*}
  X&=p\sqrt{q^2-t^2\sin^2\gamma_1}+t\sqrt{1-p^2}\sin\gamma_1-\cos\gamma_1,\\
  Y&=\sqrt{1-p^2}\sqrt{q^2-t^2\sin^2\gamma_1}+(1-pt)\sin\gamma_1 .
\end{align*}
So $Y>0$, and $X>0$ because
$p^2(q^2-t^2\sin^2\gamma_1)-\cos^2\gamma_1=(p^2q^2-1)+(1-p^2t^2)\sin^2\gamma_1>0$.
On this side $\chi=0$ reads $\cos\hat\alpha_3=\sin(\gamma_1+\hat\gamma_2)/q>0$.
At $\gamma_1=0$, $\hat\alpha_3=\pi-\hat\gamma_2-\arcsin p\in(0,\pi)$, and
$\hat\alpha_3=0$ would force $q=\sin(\gamma_1+\hat\gamma_2)\le1$; so
$0<\hat\alpha_3<\pi/2$ on this side. At the corner $\gamma_1=0$ we have
$Y=q\sqrt{1-p^2}$, $X=pq-1$, and with $Z=\sqrt{q^2-2pq+1}$,
$\sin\hat\gamma_2=q\sqrt{1-p^2}/Z$ and $\sin\hat\alpha_3=(q-p)/Z$. For
$x=\frac hq\sin\hat\gamma_2$ and $y=l\sin\hat\alpha_3$,
\begin{align*}
  Z^2(1-x^2-y^2)&=(1-l^2)(q-p)^2-(1-p^2)(h^2-1)\ \ge 0,\\
  (1-l^2)Z^2(1-x^2)&=\bigl[(1-l^2)(q-p)^2-(1-p^2)(h^2-1)\bigr]+l^2(1-p^2)(h^2-1)>0
\end{align*}
by Lemma~\ref{lem:flag}(c). So $x<1$ and $\arcsin x+\arcsin y\le\pi/2$, that is,
\begin{equation}\label{eq:corner}
  (\tfrac\pi2,0)\in\mathcal W\qquad\text{and}\qquad
  \mathcal E(\tfrac\pi2,0)=\arcsin x+\arcsin y-\tfrac\pi2\le0 .
\end{equation}

\emph{A positive value.} Let $f(\gamma_1)=\frac hq\sin\hat\gamma_2(\frac\pi2,\gamma_1)$ and
$g(\gamma_1)=\mathcal E(\frac\pi2,\gamma_1)$ for $\gamma_1\in[0,\pi/2]$. The
formula for $g$ is defined and continuous where $f\le1$, and $f(0)<1$. If $f=1$ somewhere, let $e$ be the first such
point; then $g(e)=e+\arcsin(l\sin\hat\alpha_3)>0$. Otherwise let $e=\pi/2$;
then $g(e)=\arcsin(\frac hq\sin\hat\gamma_2)+\arcsin(l\sin\hat\alpha_3)>0$.
Choose $\gamma_{\mathrm{hi}}<e$ with $g(\gamma_{\mathrm{hi}})>0$. Then
$\{\pi/2\}\times[0,\gamma_{\mathrm{hi}}]\subset\mathcal W$.

\emph{Inward derivative.} At $\gamma_1=0$, $\beta_1=\arcsin(p\sin\alpha_0)$ has
derivative $0$ at $\alpha_0=\pi/2$. There $\partial_{\alpha_0}X=-q\sqrt{1-p^2}$
and $\partial_{\alpha_0}Y=qp$, so
$\partial_{\alpha_0}\hat\gamma_2=q(pX+\sqrt{1-p^2}\,Y)/(X^2+Y^2)>0$,
$\partial_{\alpha_0}\hat\alpha_3=-\partial_{\alpha_0}\hat\gamma_2$, and
$\partial_{\alpha_0}\mathcal E(\frac\pi2,0)
=1+(\varsigma_{h/q}(\hat\gamma_2)-\varsigma_l(\hat\alpha_3))\,\partial_{\alpha_0}\hat\gamma_2>1$
by~\eqref{eq:slope}.

\begin{proof}[Proof of Proposition~\ref{prop:chart}]
Since $\{\pi/2\}\times[0,\gamma_{\mathrm{hi}}]$ is compact, the segments
$\{\alpha_0\}\times[0,\gamma_{\mathrm{hi}}]$ lie in $\mathcal W$ and
$\mathcal E(\alpha_0,\gamma_{\mathrm{hi}})>0$ for $\alpha_0$ near $\pi/2$. By
\eqref{eq:corner} and the inward derivative (needed when
$\mathcal E(\frac\pi2,0)=0$), $\mathcal E(\alpha_0,0)<0$ for
$\alpha_0<\pi/2$ near $\pi/2$. For such an $\alpha_0\in(0,\pi/2)$ the
intermediate value theorem gives $\gamma_1\in(0,\gamma_{\mathrm{hi}})$ with
$\mathcal E(\alpha_0,\gamma_1)=0$.
\end{proof}

\subsection{Both flags negative}

\begin{proposition}[Case (N)]\label{prop:N}
Let $0$ be a highest secondary peak relative to $H$, $\mu_H>1$,
$\varphi^+<0$ and $\varphi^-<0$. Then $\mu$ has a regular anchor on the frame
$(0,H-1,H,n-1)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:peak}, $2\le H\le n-2$ and $\mu_{H\pm1}<\mu_H$. The frame
has readings~\eqref{eq:readings} with $i=H$:
$p=\mu_1$, $t=\mu_{H-1}$, $q=\mu_H$, $h=\mu_{H+1}$, $l=\mu_{-1}$, where
$0<p,l<1<q$ and $t,h<q$; moreover $\varphi^+=\varphi(p,t,q,l)$ and
$\varphi^-=\varphi(l,h,q,p)$. Apply Lemma~\ref{lem:crossed} to $F=\rho_1$,
$G=\rho_3$ on $[0,1]^2$; they are continuous there, because all arguments of
$\arcsin$ lie in $[0,1]$ by Lemma~\ref{lem:core}(i). By
Lemma~\ref{lem:core}(v): $\rho_1(0,v)>0$ and $\rho_3(u,0)>0$;
$\rho_3(1,v)=0$ forces $v=l$, where $\rho_1(1,l)=\varphi^+<0$;
$\rho_1(u,1)=0$ forces $u=p$, where $\rho_3(p,1)=\varphi^-<0$; and
$\rho_3(1,1)<0$. So there is a common zero $(u,v)\in(0,1)^2$. By
Lemma~\ref{lem:core}(i), $\hat L_0,\hat L_3,q\hat L_1,q\hat L_2<1$, and with
$p,l<1$ and $t,h<q$ all inequalities~\eqref{eq:walls} hold, so $\hat L\in\Omega$ and
$\Ctrl(\hat L)=0$ by Lemma~\ref{lem:core}(iii). If $T\ge\pi/2$,
Corollary~\ref{cor:rank}(b) gives the rank, and otherwise
Proposition~\ref{prop:acute}.
\end{proof}

\subsection{Conclusion}

\begin{theorem}\label{thm:anchors-exist}
Every positive profile with a strict four-vertex window admits a regular anchor.
\end{theorem}

\begin{proof}
Let $\kappa$ be such a profile. We induct on its length. If
$\kappa_a=\kappa_{a+1}$ for some $a$, delete the entry $a$. By
Lemma~\ref{lem:constant-run} the shorter word still has a window, so it admits a
regular anchor by induction, and then so does $\kappa$.

Now let $\kappa$ be adjacent-unequal, and let $H$ be a global maximum. For
$g\in\Zn$ the word $\mu^{(g)}_i=\kappa_{i+g}/\kappa_g$ is positive and
adjacent-unequal with $\mu^{(g)}_0=1$, and by
Proposition~\ref{prop:invariance} it suffices to find an anchor for one of these
words. If the maximum is attained twice, apply Proposition~\ref{prop:R} to
$\mu^{(H)}$. Otherwise, by Lemma~\ref{lem:dfv-plateau}, $\kappa$ has two distinct
plateau maxima. These are strict local maxima, so there is a strict local
maximum other than $H$; let $K$ be one of largest value. Then $0$ is a highest
secondary peak of $\mu=\mu^{(K)}$ relative to $H-K$, and $\mu_{H-K}>1$. If
$\varphi^+\ge0$, apply Proposition~\ref{prop:F}. If $\varphi^+<0\le\varphi^-$,
apply it to the reflection of $\mu$ and use
Proposition~\ref{prop:invariance}(c). If both flags are negative, apply
Proposition~\ref{prop:N}.
\end{proof}

With Theorem~\ref{thm:anchor-realizes} this proves
Theorem~\ref{thm:dfv-realizes}, and hence Theorem~\ref{thm:main}.

\section{Continuity}\label{sec:continuity}

We identify a curvature profile with a vector $\kappa\in\R^n$ and a labelled
polygon with a vector $(P_i)_{i\in\Zn}\in\C^n$, with the product topologies.

\subsection{Local continuity}

\begin{theorem}\label{thm:local}
Let $n\ge4$ and let $\kappa^0\in\R^n$ be positive with a strict four-vertex
window~\eqref{eq:dfv}. There are an open neighbourhood $V$ of $\kappa^0$ and
$C^1$ maps $h\colon V\to\R^n$ and $P\colon V\to\C^n$ such that for every
$\kappa\in V$ the half-lengths $h(\kappa)$ realize $\kappa$ and $P(\kappa)$ is
the polygon developed from them by~\eqref{eq:vertices}, normalized by
$P_0=0$. In particular $P(\kappa)$ is simple, strictly convex and coherent,
with curvature $\kappa_i$ at every vertex.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:anchors-exist}, $\kappa^0$ has a regular anchor, and
Theorem~\ref{thm:anchor-realizes} gives $V$ and $h$. The vertices
\eqref{eq:vertices} are real-analytic in $(\kappa,h)$, so $P$ is $C^1$. The
remaining properties are Section~\ref{sec:setup}.
\end{proof}

\subsection{No global continuous choice}

For $0\le s\le1$ consider the hexagon profile
\begin{equation}\label{eq:band}
  \kappa^{s} = (14,\ 11,\ 10+3s,\ 5,\ 7-3s,\ 3).
\end{equation}
Every $\kappa^s$ is positive and nonconstant. A direct check of all
quadruples of indices shows that the levels $c$ of strict four-vertex windows
of $\kappa^s$ form the set
\[
  (5,\,7-3s)\ \cup\ (11,\,10+3s),
\]
with an empty interval when the endpoints are reversed. The lower band is
nonempty for $s<2/3$ (window indices $0,3,4,5$), the upper band for $s>1/3$
(indices $0,1,2,5$). Hence every $\kappa^s$ is admissible and, by
Theorem~\ref{thm:main}, realized by a coherent convex hexagon.

\begin{figure}[t]
\centering
\includegraphics[width=0.7\textwidth]{tabachnikov/figures/hexagon.pdf}
\caption{Left: the levels of strict four-vertex windows of $\kappa^s$. Right:
realizing hexagons at $s=0$ and $s=1$ with their smallest enclosing circles.
The reciprocal enclosing radius is at most $7$ at $s=0$, at least $11$ at
$s=1$, and never $9$, so it cannot vary continuously.}
\label{fig:hexagon}
\end{figure}

A polygon $(P_i)_{i\in\Zn}$, not necessarily developed, \emph{realizes}
$\kappa$ if for every $i$ the circle through $P_{i-1},P_i,P_{i+1}$ has radius
$1/\kappa_i$.

\begin{theorem}\label{thm:hexagon}
There is no continuous map $s\mapsto P^s\in\C^6$, $s\in[0,1]$, such that each
$P^s$ is a coherent convex hexagon realizing $\kappa^s$.
\end{theorem}

The idea is to follow the smallest enclosing circle along the path. For a nonempty finite
set $X$ of points let $D(X)$ be the smallest closed disk containing $X$, and
$R(X)$ its radius. The disk $D(X)$ exists and is unique, and $R$ is continuous:
if every point moves by at most $\delta$, then $R$ changes by at most $\delta$. The \emph{contacts} are the points of $X$
on $\partial D(X)$.

\begin{lemma}\label{lem:contacts-determine}
$D(X)$ is also the smallest enclosing disk of its set of contacts.
\end{lemma}

\begin{proof}
Let $D(X)$ have center $O$ and radius $R$, and suppose a disk with center $O'$
and radius $R'<R$ contains every contact. For $O_t=(1-t)O+tO'$ and every
contact $x$,
\[
  |O_t-x|^2=(1-t)|O-x|^2+t|O'-x|^2-t(1-t)|O-O'|^2\le(1-t)R^2+tR'^2<R^2 ,
\]
and non-contacts satisfy $|O-x|<R$, hence $|O_t-x|<R$ for small $t>0$. Then a
disk of radius smaller than $R$ encloses $X$, a contradiction.
\end{proof}

In the next two lemmas $P$ is a coherent convex polygon with curvatures
$\kappa_i$, $D=D(P)$ has radius $R$, and $\omega_i$ is the circle through
$P_{i-1},P_i,P_{i+1}$, of radius $1/\kappa_i$. By coherence no three consecutive
vertices are collinear, so $P$ is strictly convex.

\begin{lemma}\label{lem:contact-comparison}
If $P_i$ is a contact, then $\kappa_i\ge1/R$. If all contacts lie in
$\{P_{i-1},P_i,P_{i+1}\}$, then $\kappa_i\le1/R$.
\end{lemma}

\begin{proof}
Place $P_i$ at the origin with $D=\{z: |z|^2\le 2\langle O,z\rangle\}$,
$|O|=R$. The circle $\omega_i$ is $\{|z|^2=2\langle C,z\rangle\}$ with $|C|=1/\kappa_i$.
By coherence $C=aQ_-+bQ_+$ with $a,b\ge0$, where $Q_\pm=P_{i\pm1}$. Since
$Q_\pm\in\omega_i\cap D$,
\[
  |C|^2=a\langle C,Q_-\rangle+b\langle C,Q_+\rangle
  =\tfrac12\bigl(a|Q_-|^2+b|Q_+|^2\bigr)
  \le a\langle O,Q_-\rangle+b\langle O,Q_+\rangle=\langle O,C\rangle\le R\,|C| ,
\]
so $1/\kappa_i=|C|\le R$. For the second claim, the closed disk bounded by
$\omega_i$ contains all contacts, so its radius is at least $R$ by
Lemma~\ref{lem:contacts-determine}.
\end{proof}

\begin{lemma}\label{lem:containing}
If the disk bounded by $\omega_j$ contains every vertex, then
$\kappa_j\le\kappa_{j-1}$ and $\kappa_j\le\kappa_{j+1}$. If $P$ is not
inscribed in a circle, there are two vertices $j\ne j'$ with
$\omega_j\ne\omega_{j'}$ whose disks contain every vertex.
\end{lemma}

\begin{proof}
The circles $\omega_j$ and $\omega_{j+1}$ both pass through $A=P_j$ and
$B=P_{j+1}$, and by coherence both centers lie in the open half-plane $H$
bounded by the line $AB$ that contains the polygon. For circles through $A$
and $B$ with centers in $H$, the parts of their disks in $H$ increase strictly
with the radius. The vertex $P_{j+2}$ lies in $H$, on $\omega_{j+1}$ and in the
disk of $\omega_j$; if $\omega_{j+1}$ had the larger radius, $P_{j+2}$ would lie in
the open disk of $\omega_{j+1}$. Hence $1/\kappa_{j+1}\le1/\kappa_j$, and
symmetrically for $j-1$. The second statement is
Dahlberg's containing-circle lemma \cite{Dahlberg2008}, which applies to
strictly convex polygons not inscribed in a circle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hexagon}]
Suppose $P^s$ is such a family and put $c(s)=1/R(P^s)$, a continuous function.
Index the vertices $0,\dots,5$ as in~\eqref{eq:band}.

\emph{$c(s)\ne9$.} If $c(s)=9$, the contacts have $\kappa_i\ge9$ by
Lemma~\ref{lem:contact-comparison}, so they lie in $\{0,1,2\}$. The same
lemma at vertex $1$ gives $11=\kappa_1\le9$, which is absurd.

\emph{$c(0)\le7$.} If $c(0)>7$, the contacts lie in $\{0,1,2\}$, so
$c(0)\ge\kappa_1=11$. Then vertex $2$, with $\kappa_2=10$, is not a contact,
the contacts lie in $\{0,1\}\subset\{5,0,1\}$, and $c(0)\ge\kappa_0=14$. Now
the only possible contact is vertex $0$, and by
Lemma~\ref{lem:contacts-determine} the enclosing radius would be $0$.

\emph{$c(1)\ge11$.} Here $\kappa^1=(14,11,13,5,4,3)$. The hexagon is not
inscribed in a circle, since its profile is not constant. By
Lemma~\ref{lem:containing} there are two distinct vertices whose curvature
disks contain the polygon, and each is a weak local minimum of $\kappa^1$.
The only weak local minima are vertices $1$ and $5$, so vertex $1$ qualifies,
and $R\le1/\kappa_1=1/11$.

By the intermediate value theorem $c(s)=9$ for some $s$, a contradiction.
\end{proof}

\section{Circles tangent to consecutive sides}\label{sec:side-tangent}

A second discrete curvature of a convex polygon is the reciprocal radius of the
inward circle tangent to three consecutive supporting lines. Wegner's
four-edge theorem concerns these radii \cite[Theorem~1]{Wegner1994}; see also
\cite[Corollary~21.11]{Pak2010}. We prove its converse. The construction starts
from a polygon circumscribed about the unit circle and scales its edges; it does
not use Sections~\ref{sec:anchor}--\ref{sec:constructions}.

\begin{definition}\label{def:side-tangent-circle}
Let $P_i$ be the vertices of a counterclockwise strictly convex polygon,
with outward unit normal $N_i$ on edge $[P_i,P_{i+1}]$.
The \emph{inward three-line circle at edge $i$} has center $C_i$ and radius
$r_i>0$ satisfying
\begin{equation}\label{eq:side-tangent-distances}
 \langle N_{i-1},P_i-C_i\rangle
 =\langle N_i,P_i-C_i\rangle
 =\langle N_{i+1},P_{i+1}-C_i\rangle=r_i.
\end{equation}
Its point of contact with the line $P_iP_{i+1}$ is required to lie in the open
edge $(P_i,P_{i+1})$. The other two contacts may lie on the extensions of the
neighbouring edges, and the circle need not be contained in the polygon. The
three distinct unit vectors $N_{i-1},N_i,N_{i+1}$ are affinely independent, so
the linear equations~\eqref{eq:side-tangent-distances} determine $C_i$ and $r_i$
uniquely.
\end{definition}

We say that a cyclic sequence $c$ has \emph{four sign changes} if there are
$i_1<i_2<i_3<i_4<i_1+n$ with
$c_{i_1}>0$, $c_{i_2}<0$, $c_{i_3}>0$ and $c_{i_4}<0$. Zero terms are allowed.

\begin{theorem}\label{thm:side-tangent-converse}
Let $n\ge4$ and let $r_1,\dots,r_n>0$ be a cyclic sequence. There is a simple,
strictly convex polygon whose inward three-line circle at edge $i$ has radius
$r_i$ for every $i$ if and only if $r$ is constant or the sequence
$c_i=r_{i-1}-r_i$ has four sign changes.
\end{theorem}

The main ingredient is a polygon circumscribed about the unit circle whose
vertices, weighted by the $c_i$, sum to zero (Figure~\ref{fig:side-tangent-construction}).

\begin{lemma}\label{lem:side-tangent-balance}
Suppose $\sum_i c_i=0$ and $c$ has four sign changes. There is a
counterclockwise strictly convex polygon $Y_i$, circumscribed about the unit circle with each
contact in its open edge, such that $\sum_i c_iY_i=0$.
\end{lemma}

\begin{proof}
\textbf{Step 1: a degenerate polygon.} Choose four indices with alternating
signs of $c_i$, and place their labels at the corners $(1,1)$, $(-1,1)$,
$(-1,-1)$, $(1,-1)$ of a square, in this order. Place all labels between two
of them at the midpoint of the corresponding side. Let $X_i$ be the resulting
points, and consider the vector field
\[
 G(a)=\sum_i\frac{c_i X_i}{1-\langle a,X_i\rangle}.
\]
For small $\varepsilon>0$ all denominators are positive on the diamond
$D_\varepsilon=\{(x,y):|x|+|y|\le1-\varepsilon\}$. Let the coefficients at the
corners be $\alpha,-\beta,\gamma,-\delta$ with $\alpha,\beta,\gamma,\delta>0$,
and let $u$ and $v$ be the sums of the coefficients at the left and the right
midpoint. On the part $y\ge|x|$ of the boundary of $D_\varepsilon$ one of the
two upper corners has denominator $\varepsilon$, so the first component of $G$
satisfies
\[
 G_1(x,y)\ge
 \frac{\min(\alpha,\beta)}{\varepsilon}
       -\gamma-\delta-2|u|-2|v|>0.
\]
The upper and lower midpoints do not contribute to $G_1$. In the same way
$G_2<0$ on the left, $G_1<0$ on the bottom and $G_2>0$ on the right part of
the boundary. Thus $G$ has winding number $-1$ along the boundary.

\textbf{Step 2: a genuine polygon.} Now separate the labels at each midpoint, by
turning the corresponding side into several tangent lines of the unit circle
with slightly different normals. This gives polygons $X_i^{\eta}$ circumscribed
about the unit circle, with every contact in its open edge, that converge to
$X_i$ as $\eta\downarrow0$. For small $\eta$ the denominators stay positive on
$D_\varepsilon$ and the boundary inequalities still hold. So the field $G$ of
$X_i^\eta$ has winding number $-1$, and hence a zero $a\in D_\varepsilon$. In
particular $|a|<1$.

\textbf{Step 3: a projective map.} Set $\sigma=\sqrt{1-|a|^2}$ and
\[
 A=\sigma I+\frac{aa^{\mathsf T}}{1+\sigma},\qquad
 B_a(x)=\frac{Ax-a}{1-\langle a,x\rangle}.
\]
Since $Aa=a$ and $A^2=\sigma^2I+aa^{\mathsf T}$, we have
$1-|B_a(x)|^2=\sigma^2(1-|x|^2)/(1-\langle a,x\rangle)^2$. So the projective map
$B_a$ preserves the unit circle and its tangent lines. The denominator is
positive at the vertices, hence on the whole polygon, and the matrix
$\bigl(\begin{smallmatrix}A&-a\\-a^{\mathsf T}&1\end{smallmatrix}\bigr)$ of
$B_a$ has determinant $\sigma^3>0$. So $B_a$ also preserves strict convexity,
the counterclockwise order and the open contacts of our polygon. Since $\sum_i c_i=0$ and $G(a)=0$,
\[
 \sum_i\frac{c_i}{1-\langle a,X_i^{\eta}\rangle}
 =\langle a,G(a)\rangle=0,
 \qquad
 \sum_i c_i B_a(X_i^{\eta})=A G(a)-a\langle a,G(a)\rangle=0.
\]
So the vertices $Y_i=B_a(X_i^{\eta})$ have the required properties.
\end{proof}

\begin{lemma}\label{lem:side-tangent-scaling}
Let $Y_i$ be a counterclockwise strictly convex polygon circumscribed about the unit circle,
with its contacts in its open edges. If $r_i>0$ and
$\sum_i(r_{i-1}-r_i)Y_i=0$, the cyclic edge equations
\begin{equation}\label{eq:side-tangent-scaling}
 P_{i+1}-P_i=r_i(Y_{i+1}-Y_i)
\end{equation}
define a closed simple strictly convex polygon. Its inward three-line
circle at edge $i$ has center $C_i=P_i-r_iY_i$ and radius $r_i$.
\end{lemma}

\begin{proof}
Summation by parts gives
\[
  \sum_i r_i(Y_{i+1}-Y_i)=\sum_i(r_{i-1}-r_i)Y_i=0,
\]
so the edges close. They have the directions of the edges of $Y$, hence total
turn $2\pi$. The proof of Proposition~\ref{prop:convex} uses only that the edges
have positive lengths and turn left by angles in $(0,\pi)$ with sum $2\pi$. So
$P$ is simple and strictly convex.

The outward normals satisfy
$\langle N_{i-1},Y_i\rangle=\langle N_i,Y_i\rangle=1$ and
$\langle N_{i+1},Y_{i+1}\rangle=1$. Substituting
$C_i=P_i-r_iY_i=P_{i+1}-r_iY_{i+1}$ gives the three
equations~\eqref{eq:side-tangent-distances}. The contact with edge $i$ is the
image of $N_i$ under the map $x\mapsto C_i+r_ix$, which sends $[Y_i,Y_{i+1}]$
to $[P_i,P_{i+1}]$. So it lies in the open edge.
\end{proof}

\begin{figure}[tb]
\centering
\includegraphics[width=0.72\textwidth]{tabachnikov/figures/side-tangent-construction.pdf}
\caption{A polygon $Y$ circumscribed about the unit circle with
$\sum_ic_iY_i=0$ (left), and the polygon $P$ obtained by scaling its edges
(right), for the radii $(1,2,1,\frac32,1,2,1,\frac32)$. The signs at the
vertices $Y_i$ are those of $c_i$.}
\label{fig:side-tangent-construction}
\end{figure}

The necessity of the condition is Wegner's four-edge theorem
\cite[Theorem~1]{Wegner1994}. For the circles of
Definition~\ref{def:side-tangent-circle} we prove it by the argument of
\cite[Theorem~21.15]{Pak2010}, allowing zero coefficients.

\begin{lemma}\label{lem:side-tangent-signs}
Let $Y_i$ be the cyclic vertices of a counterclockwise strictly convex polygon. If
$\sum_i c_i=0$ and $\sum_i c_iY_i=0$, then either every $c_i=0$ or $c$ has four
sign changes.
\end{lemma}

\begin{proof}
Let $c\ne0$. Then $c$ takes both signs. Suppose it does not have four sign
changes. Then the cycle splits into a block with all $c_i\le0$ and a block with
all $c_i\ge0$. We may start the first block at an index $a$ with $c_a<0$ and the
second at an index $b$ with $c_b>0$, where $a<b<a+n$. By strict convexity the
signed area $[Y_a,Y_b,Y_i]$ is negative for $i\in(a,b)$ and positive for
$i\in(b,a+n)$. Thus
\[
 c_i[Y_a,Y_b,Y_i]\ge0\quad\text{for every }i,
 \qquad \sum_i c_i[Y_a,Y_b,Y_i]=0,
\]
where the equality holds because the area is affine in $Y_i$. So every summand
vanishes, and $c_i=0$ for $i\ne a,b$. The two balance equations then give
$c_a(Y_a-Y_b)=0$, contradicting $c_a<0$ and $Y_a\ne Y_b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:side-tangent-converse}]
Let the condition hold. For nonconstant $r$, apply
Lemma~\ref{lem:side-tangent-balance} to $c$, whose sum is zero, and then
Lemma~\ref{lem:side-tangent-scaling}. For constant $r$, scale a regular polygon
circumscribed about the unit circle.

For necessity, let $P$ be
such a polygon with circles $(C_i,r_i)$, and set $Y_i=(P_i-C_i)/r_i$.
By~\eqref{eq:side-tangent-distances},
\[
  \langle N_{i-1},Y_i\rangle=\langle N_i,Y_i\rangle=1 .
\]
These normals are linearly independent, so the two equations determine $Y_i$.
The circle at edge $i-1$ satisfies the same two equations at $P_i$, so
$Y_i=(P_i-C_{i-1})/r_{i-1}$ as well. Hence
\[
 Y_{i+1}-Y_i=\frac{P_{i+1}-C_i}{r_i}-\frac{P_i-C_i}{r_i}=\frac{P_{i+1}-P_i}{r_i}.
\]
So $Y$ is closed and has the edge directions of $P$, and it is strictly convex as
in the proof of Lemma~\ref{lem:side-tangent-scaling}. Summation by parts gives
$\sum_i(r_{i-1}-r_i)Y_i=0$, and the differences $r_{i-1}-r_i$ sum to zero. By
Lemma~\ref{lem:side-tangent-signs} they all vanish or have four sign changes.
\end{proof}

\section{Open problems}\label{sec:discussion}

\begin{problem}
For $n=4$ and $n=5$, is there a continuous map that sends every positive
sequence with a strict four-vertex window to a coherent convex polygon with
these curvatures? The hexagons of Theorem~\ref{thm:hexagon} show that there is
none for $n=6$.
\end{problem}

The second problem concerns sequences with negative terms. For signed
curvatures a strict four-vertex window is not sufficient.

\begin{example}\label{ex:mixed-sign}
For any $M,\varepsilon>0$, the sequence $(M,-\varepsilon,M,-\varepsilon)$ has a
strict four-vertex window at level $0$, but it is not the signed Menger
curvature of an oriented simple quadrilateral. To see this, let
$\theta_i\in(-\pi,\pi)$ be the exterior angles of a counterclockwise simple
polygon. They sum to $2\pi$, and by~\eqref{eq:menger}
\[
 \kappa_i=\frac{2\sin\theta_i}{|P_{i+1}-P_{i-1}|},
\]
so $\kappa_i$ and $\theta_i$ have the same sign. Each $\theta_i$ is less than
$\pi$, so at least three of them, and hence at least three of the $\kappa_i$,
are positive. For a clockwise polygon at least three are negative.
\end{example}

\begin{problem}
Which cyclic sequences of real numbers are the signed Menger curvatures of a
counterclockwise simple polygon that is locally regular in the sense of
Dahlberg~\cite{Dahlberg2008}? By the argument above, at least three terms must
be positive. Is this sufficient together with a strict four-vertex window?
\end{problem}

\subsection*{Acknowledgements}
The author would like to thank Aristotle, Claude, Codex, Deepseek for helpful
discussions. The proofs have been assisted with the use of AI but the author
takes full responsibility for their correctness.

\appendix
\section{The acute orthogonal case}\label{sec:elimination}

We prove Proposition~\ref{prop:acute}. Let $L=\hat L(u,v)$ be as there and
suppose that $D\Ctrl(L)$ is not onto. We derive a contradiction by elimination.
The polynomial identities below follow by expansion.

\paragraph{Coordinates.} By Lemma~\ref{lem:core}(i),
$\cos\alpha_0=v\hat L_2$, $\cos\alpha_3=u\hat L_1$, $\cos\gamma_1=v\hat L_3$ and
$\cos\gamma_2=u\hat L_0$, hence
\begin{equation}\label{eq:tan}
  \tan\alpha_0\tan\gamma_2=\tan\alpha_3\tan\gamma_1=\frac{q}{uv}>1 .
\end{equation}
Put $x=\tan\alpha_0/\tan\gamma_1$, $y=1/(\tan\gamma_1\tan\gamma_2)$,
$w=1/\tan\gamma_2$ and $m=w^2$. By~\eqref{eq:tan}, $\tan\alpha_0=xw/y$,
$\tan\alpha_3=x/w$, $\tan\gamma_1=w/y$ and $\tan\gamma_2=1/w$. Since
$T<\pi/2$, $\tan\gamma_1\tan\gamma_2<1$, so $y>1$; and
$x/y=\tan\alpha_0\tan\gamma_2>1$, so $x>y>1$. With
$\lambda_*=\cos\alpha_0\cos\alpha_3/y>0$ one finds
\begin{equation}\label{eq:cos}
  \cos S=\lambda_*\,(y-x^2),\qquad \frac{\cos T}{q}=\lambda_*\,x\,(y-1);
\end{equation}
the first is $\cos S=\cos\alpha_0\cos\alpha_3(1-\tan\alpha_0\tan\alpha_3)$, and
the second uses $q\sin\alpha_3\cos\alpha_0=\cos\gamma_1\sin\gamma_2$, which
follows from the cosine relations above.

\paragraph{The equations.} By Lemma~\ref{lem:rank}, $AD=BC$. Put $a=A/2$, $b=C/2$
and $\tau=A/B$. Then $B=2a/\tau$ and $D=2b/\tau$, and since $0<p,l<1$ and
$t,h<q$, all of $A,B,C,D$ lie in $(0,1)$:
\begin{equation}\label{eq:ranges}
  0<a<\tfrac12,\quad 0<b<\tfrac12,\quad 2a<\tau,\quad 2b<\tau .
\end{equation}
Substituting~\eqref{eq:cos} into the second equation of~\eqref{eq:minors}
and dividing by $\lambda_*B$ gives
\begin{equation}\label{eq:affine}
  \mathcal A:=-(x+1)(x-y)(1+\tau)+2(x^2-y)b-2x(y-1)a=0 .
\end{equation}
Since $\tan\arcsin(c\sin z)=\varsigma_c(z)\tan z$, the four arcsines in $\beta_1$ and $\beta_3$
have tangents $(1-2a)\,xw/y$, $(1-2b)\,w/y$, $(1-2b/\tau)/w$ and
$(1-2a/\tau)\,x/w$. The equations $\varepsilon_1=0$ and $\varepsilon_3=0$ say
that four angles with nonzero cosines sum to $\pi$, and for such angles
$(\tan z_1\tan z_2-1)(\tan z_3+\tan z_4)=(\tan z_1+\tan z_2)(1-\tan z_3\tan z_4)$.
Clearing denominators gives
\begin{align}
  \mathcal E_1&:=y(x-m)\bigl(x(1-2a)+(1-2b)\bigr)
     -(x+1)\bigl(y^2-xm(1-2a)(1-2b)\bigr)=0,\label{eq:E1}\\
  \mathcal E_2&:=(xm-y^2)\,\tau\bigl(\tau-2b+x(\tau-2a)\bigr)
     -y(x+1)\bigl(m\tau^2-x(\tau-2b)(\tau-2a)\bigr)=0.\label{eq:E2}
\end{align}
So Proposition~\ref{prop:acute} follows from the next lemma.

\begin{lemma}\label{lem:elim}
There are no reals $x,y,m,a,b,\tau$ with $1<y<x$, $m>0$,
$a>0$, $0<b<\tfrac12$, $2a<\tau$ and $2b<\tau$ satisfying
\eqref{eq:affine}, \eqref{eq:E1} and~\eqref{eq:E2}.
\end{lemma}

\begin{proof}
Put
\[
  D_0=x(x+1)a-(x^2-y),\qquad N_0=(x+1)(x-y)+2x(y-1)a,\qquad
  \mathcal H=2bD_0+N_0 .
\]
\textbf{Step 1: $\mathcal H=0$.} Write $\mathcal E_1=c_1m+d_1$ and
$\mathcal E_2=c_2m+d_2$; then $c_1d_2-d_1c_2=0$. Solving
\eqref{eq:affine} for $\tau$ (note $(x+1)(x-y)\ne0$) and substituting, one has
the identity of rational functions
\begin{equation}\label{eq:resultant}
  (x+1)(x-y)\,(c_1d_2-d_1c_2)\big|_{\tau=\tau(a,b)}
  =8xy\,(a-b)\,\bigl(b(x^2-y)+x^2a(y-1)\bigr)\,\mathcal H.
\end{equation}
If $a=b$, then \eqref{eq:affine} reads $(x+1)(x-y)(2a-1-\tau)=0$, so
$\tau=2a-1<2a$, contradicting $\tau>2a$. Also $b(x^2-y)+x^2a(y-1)>0$. Hence
$\mathcal H=0$.

\textbf{Step 2: two consequences.} The identities
\[
  (x+1)\bigl((x-y)\tau-2bxa\bigr)+\mathcal H+\mathcal A=0,
  \qquad
  D_0\,\mathcal E_1+(x+1)\,\mathcal C=c_H\,\mathcal H,
\]
with $c_H=2mx^2a-mx^2+2mxa-mx+my-xy$ and
$\mathcal C=m\,x\,\mathcal D(a)+y\,\mathcal P(a)$, where
\begin{align*}
  \mathcal P(a)&=2x^3a^2+(-3x^3+x^2y+x^2+xy)\,a+(x^3-x^2y-x^2+y^2),\\
  \mathcal D(a)&=2x(x+y-1)\,a^2+(-x^2-xy+3x-y)\,a+(y-x),
\end{align*}
give $(x-y)\tau=2bxa$ and $\mathcal C=0$.

\textbf{Step 3: an interval for $a$.} $N_0>0$, and $2bD_0=-N_0$ gives $D_0<0$.
From $(x-y)\tau=2bxa$ and $\tau>2b$ we get $a>(x-y)/x$. From $\mathcal H=0$,
$N_0+D_0=(1-2b)D_0<0$, and $N_0+D_0=x\bigl(a(x+2y-1)-(y-1)\bigr)$. Thus
\begin{equation}\label{eq:interval}
  a_-:=\frac{x-y}{x}<a<a_+:=\frac{y-1}{x+2y-1},
\end{equation}
and in particular $a_-<a_+$, which is equivalent to $x^2-2y^2+y<0$.

\textbf{Step 4: signs.} $\mathcal P$ and $\mathcal D$ are convex
quadratics in $a$, so it suffices that each is negative at two points
bracketing~\eqref{eq:interval}. Direct evaluation gives
\begin{align*}
  \mathcal P(a_-)&=-xy(x-y), &
  \mathcal P\Bigl(\tfrac{x^2-y}{x(x+1)}\Bigr)&=-\frac{x(x+y)(x^2-2y+1)}{(x+1)^2},\\
  \mathcal D(a_-)&=\frac{(x-y)(x^2-xy-2y^2+y)}{x}, &
  \mathcal D(a_+)&=-\frac{y(x+y)(x^2-2y+1)}{(x+2y-1)^2}.
\end{align*}
Here $x^2-2y+1>2x-2y>0$, $x^2-xy-2y^2+y<x^2-2y^2+y<0$, and
$a_+<\frac{x^2-y}{x(x+1)}$, which after cross-multiplying is
$(x+y)(x^2-2y+1)>0$. So $\mathcal P(a)<0$ and $\mathcal D(a)<0$, hence
$\mathcal C<0$, contradicting $\mathcal C=0$.
\end{proof}

\small
\bibliographystyle{amsplain}
\bibliography{tabachnikov/refs}

\end{document}